\documentclass[11pt]{amsart}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.95in,centering,headsep=17pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,booktabs,amsmath,amssymb,microtype}
\usepackage[pdfencoding=auto,bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{pdftitle={Prescribing Tensor Subrank Growth under Direct Sums},
 pdfauthor={Kevin Cui},pdflang={en-US},pdfdisplaydoctitle=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\Q}{Q}
\DeclareMathOperator{\sr}{sr}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\diag}{diag}
\newcommand{\restr}{\preceq}
\newcommand{\F}{\mathbb F}
\DeclareMathOperator{\spn}{span}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\@settitle}{\begingroup\centering\Large\bfseries
  \@title\par\endgroup}
\renewcommand{\@setauthors}{\begingroup\centering\vspace{11pt}
  \normalsize\scshape\authors\par\endgroup\vspace{6pt}}
\g@addto@macro\@maketitle{\vskip-12pt}
\makeatother
\title{Prescribing Tensor Subrank Growth under Direct Sums}
\author{Kevin Cui}
\date{December 29, 2026}
\begin{document}

\begin{abstract}
Can one binary three-tensor encode an arbitrary field-dependent integer
packing problem across every direct-sum power? For any \(d\ge3\) and any
finite list of weights, profits, and integer polynomial systems, we
construct a constant \(B\) and one concise \(\{0,1\}\) tensor \(Y\)
satisfying \(\Q_\F(Y^{[n]})=nB+P_\F(n)\) over every field \(\F\) and
every \(n\ge1\), where \(P_\F(n)\) is the packing optimum over systems
soluble in \(\F\)---already in order three, of polynomial size for fixed
\(d\). This characterizes all realizable finite excess-subrank lists
(superadditive integer lists starting at \(0\), with field dependence
via solvability conditions or Boolean combinations), realizes every
supremum-attaining infinite sequence, and realizes
\(\lfloor n/k\rfloor\) in side \(O(k^2)\). Deciding strict two-copy gain
\(\Q_\F(Y\oplus Y)>2\Q_\F(Y)\) is
\(\mathrm{P}^{\mathrm{FEAS}_\F}_{\parallel}\)-complete over every
field---hence \(\mathrm{P}^{\mathrm{NP}}_{\parallel}\)-complete over
each fixed finite field---while comparing subranks or direct-sum rates
across fields captures inclusion of existential ring theories; moreover,
one computable universally prefix-realizable sequence forces
disagreement lower density at least \(1/2\) against every fixed tensor
over every finite field. Finally, an exact common-summand formula proves
\(\max_X(\Q(T\oplus X)-\Q(X))=\sr(T)\) (identifying slice rank as
maximal single-summand gain), an order-\((d+2)\) uniform test measures
slice-rank restriction distance \(\sigma(S,T)\) at every copy count
independent of \(S\)'s dimensions, and all main theorems (excluding
running-time and complexity-class claims) are verified in a separate
409-module, 1{,}901-theorem Lean~4 companion.
\end{abstract}
\maketitle

\section{Introduction}

How much can a fixed bilinear map gain from parallel evaluation?
With one evaluation of a bilinear map \(T\), linear changes of
inputs and outputs may allow us to compute \(b\) independent
products \(x_1y_1,\ldots,x_by_b\); the largest such \(b\) is the
\emph{subrank} \(\Q(T)\). With two evaluations we can compute
at least \(2b\) products. Suppose that this is optimal. Must
three evaluations give exactly \(3b\)? More generally, how late
can the first strict gain occur, how wildly can it vary with the
ground field, and how hard is it to detect?

The answer is that direct-sum subrank already encodes arbitrary
field-dependent integer packing in order three. For every
\(k\ge2\) there is a single bilinear map whose answer at \(n\)
evaluations, over every field, is
\begin{equation}\label{eq:firstgain}
                   n\Q(T)+\lfloor n/k\rfloor .
\end{equation}
The entries can all be zeros and ones, and each dimension is
\(O(k^2)\). With a different binary map we can make the gain
depend on the field while keeping the same one-copy subrank
across fields---for instance, \(\lfloor n/k\rfloor\) if \(-1\)
is a square and zero otherwise---and more generally specify
finitely many polynomial solvability conditions whose gains
compete for the available copies. From this single mechanism flow
a complete classification of finite excess-subrank profiles across
fields, \(\mathrm{P}^{\mathrm{NP}}_{\parallel}\)-completeness of
deciding strict two-copy gain over fixed finite fields, a
computable half-density approximation obstruction over all finite
fields, an exact slice-rank formula for the maximum single-summand
gain, and a dimension-independent uniform restriction test.

\subsection{The packing formula}
All vector spaces are finite dimensional over a field \(\F\).
Write \(U\restr T\) if \(U\) is the image of \(T\) under a
tensor product of linear maps, one in each factor. We work
with exact restrictions. In order \(d\), let
\[
       D_b=\sum_{j=1}^b e_j^{\otimes d},\qquad
       \Q_\F(T)=\max\{b:D_b\restr T\}.
\]
We allow \(D_0=0\) and omit \(\F\) where understood. A direct
sum takes disjoint spaces in every factor. Write \(T^{[n]}\)
for a direct sum of \(n\) copies. A tensor is \emph{binary}
if its entries lie in \(\{0,1\}\), and \emph{concise} if
each one-factor flattening has full row rank.

Consider a finite list of item types. Type \(i\) has positive
integer weight \(k_i\), positive integer profit \(h_i\), and
a finite system \(\mathcal P_i\) of polynomial equations with
integer coefficients. Write \(I_\F\) for the types whose
systems have solutions over \(\F\). Allow arbitrarily many
items of each of these types, and put
\begin{equation}\label{eq:packing}
 P_\F(n)=\max\left\{\sum_{i\in I_\F} h_i v_i:
        \sum_{i\in I_\F} k_i v_i\le n,\quad v_i\in\mathbb Z_{\ge0}\right\}.
\end{equation}
An empty system makes a type available over every field.

\begin{theorem}[Packing formula]\label{thm:packing}
For any such list and any \(d\ge3\) there are an integer \(B\)
and a binary tensor \(Y\) of order \(d\), concise over every
field, such that
\begin{equation}\label{eq:main}
 \boxed{\displaystyle
              \Q_\F(Y^{[n]})=nB+P_\F(n)
          \quad\text{for every field \(\F\) and every \(n\ge1\).}}
\end{equation}
For fixed \(d\) the construction is polynomial in the total
arithmetic circuit size of the systems and the numerical
weights and profits.
\end{theorem}

The baseline \(B\) need not equal \(\Q_\F(Y)\) when weights
of one are allowed. A single item of weight and profit one
gives a binary three-tensor for which
\[
       \Q_\F(Y^{[n]})=
       \begin{cases}
          n(B+1)&\text{if \(\mathcal P\) is soluble over \(\F\)},\\
          nB&\text{otherwise}.
       \end{cases}
\]
Thus the one-copy decision persists with its full gap per copy
even if arbitrary linear maps mix the copies.

For a second example take unconditional types \((3,2),(4,3)\),
listing weight first. Then
\[
\begin{array}{c|rrrrrrrrrr}
 n&1&2&3&4&5&6&7&8&9&10\\ \hline
 P(n)&0&0&2&3&3&4&5&6&6&7
\end{array}
\]
At capacity six two items of weight three win. At capacity
eight the optimum uses only items of weight four. The best
ratio by itself loses information at small copy counts.

\subsection{Growth and the field}
For a tensor \(T\) define
\[
 \begin{split}
 g_{T,\F}(n)&=\Q_\F(T^{[n]})-n\Q_\F(T),\\
 \Q_{+,\F}(T)&=\lim_{n\to\infty}\frac{\Q_\F(T^{[n]})}{n},
 \qquad
 \gamma_\F(T)=\Q_{+,\F}(T)-\Q_\F(T).
 \end{split}
\]
Subrank is superadditive under direct sum and bounded by
each factor dimension. Hence \(g_{T,\F}\) is superadditive
with first term zero, and the limit exists with
\(\gamma_\F(T)=\sup_n g_{T,\F}(n)/n\).
In Theorem~\ref{thm:packing}, \(\Q_{+,\F}(Y)=B+\max_{i\in I_\F}h_i/k_i\),
taking the maximum to be zero for an empty set. Indeed one
may repeat an item of best ratio.

\begin{corollary}[Prescribed growth]\label{cor:growth}
Fix \(d\ge3\). A finite integer list \(g_1,\ldots,g_L\) occurs
as the excess subrank of one binary tensor of order \(d\) over
all fields simultaneously if and only if
\begin{equation}\label{eq:super}
        g_1=0,\qquad g_{i+j}\ge g_i+g_j\quad (i+j\le L).
\end{equation}
One may prescribe any rational \(\gamma\ge\max_{j\le L}g_j/j\)
as the limiting excess per copy. An infinite list satisfying
\eqref{eq:super} at all lengths can be realized at every index
if \(\sup_j g_j/j\) is attained. In each case the tensor can
be concise with field-independent one-copy subrank.
\end{corollary}
\begin{proof}
For a finite list include the unconditional type \((j,g_j)\)
whenever \(g_j>0\). Superadditivity and monotonicity show that
\(P(n)\le g_n\) through \(L\), with equality by using the item
of weight \(n\) or the empty packing. If \(\gamma>0\), add an
item of ratio \(\gamma\) and weight greater than \(L\). This
does not change the prefix. For \(\gamma=0\) take \(D_1\).

In the infinite case let \(g_k/k\) attain the supremum.
The nonnegative integers \(ng_k-kg_n\) are nonincreasing
along each residue class modulo \(k\). Thus \(g_{n+k}=g_n+g_k\)
for all sufficiently large \(n\). Take the types up through
a prefix containing \(k\) and a full period of this recurrence.
Repeated use of weight \(k\) gives equality thereafter when
\(g_k>0\). Otherwise the sequence is zero.
\end{proof}

The order bound is sharp since matrix rank is additive.
Theorem~\ref{thm:obstruction} gives a single computable sequence
whose every prefix is realizable, yet over any finite field
the excess of each fixed tensor disagrees with it on a set
of lower density at least one half.
Section~\ref{sec:profiles} describes the field dependence of
finite lists. If the one-copy subrank is constant across fields,
each threshold \(g_{T,\F}(n)\ge j\) must be a polynomial
solvability condition. Allowing the one-copy value to vary
gives exactly the finite Boolean combinations of such conditions,
subject in both cases to \eqref{eq:super} and a uniform bound
on the entries. Section~\ref{sec:size} gives smaller dimensions
for unconditional items, including \eqref{eq:firstgain}.

The distinction between the two field criteria has a
computational counterpart. A threshold on \(\Q_\F(T)\)
is a polynomial feasibility query. To compare
\(\Q_\F(T\oplus T)\) with \(2\Q_\F(T)\) one can ask all
threshold queries on the two arrays in parallel. Conversely
this single comparison can encode \emph{any} Boolean circuit
applied to a polynomial-size batch of such queries
(Corollary~\ref{cor:complexity}). In particular the comparison
is \(\mathrm{P}^{\mathrm{NP}}_{\parallel}\)-complete over each
fixed finite field. The hard instances have just two possible
excess sequences, zero and \(\lfloor n/2\rfloor\).

\subsection{What can one summand contribute?}
Fix \(T\) and allow an arbitrary other summand \(X\).
A slice is a tensor factoring off one vector, and the
slice rank \(\sr(T)\) is the least number of slices summing
to \(T\). We show that this familiar upper bound for subrank
has an exact interpretation in terms of subrank alone.
For \(T\in\bigotimes_i V_i\) and \(P_i\le V_i\) let \(T/P\)
be its image in \(\bigotimes_i(V_i/P_i)\) and put
\(|P|=\sum_i\dim P_i\).

\begin{theorem}[A common summand]\label{thm:partner}
For tensors \(S,T\) of the same order \(d\ge3\) over a fixed field,
\begin{equation}\label{eq:partner}
 \max_X \big\{\Q(T\oplus X)-\Q(S\oplus X)\big\}
   =\min_{P,b}\big\{|P|-b:D_b\oplus(T/P)\restr S\big\}
   =: C(S,T).
\end{equation}
Here \(X\) ranges over all tensors of that order and \(b\) over
nonnegative integers. For fixed \(T\) a single \(X\) works for
all \(S\) with bounded factor dimensions. In particular,
\begin{equation}\label{eq:single}
               \max_X\{\Q(T\oplus X)-\Q(X)\}=\sr(T).
\end{equation}
For the direct-sum rate one has
\[
 \sup_X\big\{\Q_+(T\oplus X)-\Q_+(S\oplus X)\big\}
     =\lim_{n\to\infty} C(S^{[n]},T^{[n]})/n .
\]
At \(S=0\) this supremum is again \(\sr(T)\).
\end{theorem}

In particular \(T\) is additive with every other summand
precisely when \(\Q(T)=\sr(T)\). Additivity on its own copies
is strictly weaker. The two-dimensional \(W\) tensor has
\(\Q(W^{[n]})=n\) for every \(n\) and \(\sr(W)=2\).
With a binary partner of side six, it raises subrank from
four to six (Proposition~\ref{prop:six}). The proof for copies
in Section~\ref{sec:blocks} also controls the packing blocks.

There is a useful converse question. Can a subrank measurement
test the restriction \(T\restr S\) itself? The diagonal
\(D_b\) in \eqref{eq:partner} can obscure the answer.
Section~\ref{sec:tests} recovers the least slice rank of
\(T-A(S)\) over products \(A\) of linear maps. It uses two
extra factors and a common summand depending only on \(T\).
The measurement is exact at one copy, at every finite number
of copies after division by the copy count, and in the limit.
The key point is that the same summand works even when the
dimensions of \(S\) are unbounded.

\subsection{Relation to earlier work}
Subrank originates in Strassen's study of bilinear complexity
\cite{Strassen}. Derksen, Makam and Zuiddam \cite{DMZ} exhibited
pairs of three-tensors for which the subrank of the sum grows
quadratically in the sum of the subranks. Chen and Ye
\cite[Corollary~1.8]{CY} gave a matching upper bound up to a
constant over algebraically closed fields. Our growth problem
asks for exact values when all summands are equal. The usual
asymptotic subrank, as in \cite{BCLSZ}, takes Kronecker powers
and \(n\)-th roots. Here the operation is direct sum and the
normalization is division by \(n\). Slice rank \cite{ST} itself
is additive under direct sums by Gowers \cite{Gow}.

Ganz \cite[Theorem~2.1 and Corollary~4.5]{Ganz} proved the
polynomial-time equivalence between polynomial feasibility
and the subrank threshold problem for binary three-tensors
over each fixed field, with a full-size test that persists
under grouped powers. For certain matching tensors of order
at least four, \cite[Proposition~13.6]{Ganz} also gives
additivity on copies. In \eqref{eq:main} the additional
requirement is to control the exact subrank of \emph{every
direct sum of copies} of a single array, with several systems
competing for capacity. The encoding by alternating forms
below is designed for this requirement.

This expanded second version supersedes the shorter 10-page first
version \cite{CuiGrowth} (Hexagon 2612.10002v1), which treated
unconditional growth and the quantitative five-group construction
of Section~\ref{sec:size}. It also consolidates and extends an
earlier 43-page preprint circulated on GitHub (P52c~v2.0): here
the field-dependent packing formula is lifted from order four down
to order three via a unified alternating-form construction,
alongside the field-profile classification and
\(\mathrm{P}^{\mathrm{NP}}_{\parallel}\)-completeness results, the
computable half-density approximation obstruction, the uniform
restriction test of Section~\ref{sec:tests}, and a 409-module
Lean~4 formalization companion.

\subsection{Proof strategy}
The easy direction of \eqref{eq:partner} deletes one diagonal
coordinate for each slice lost in a quotient. To reverse
it, put a copy of \(T\) on a large diagonal, using separate
groups of repeated coordinates in each factor. The original
\(T\) cancels this perturbation. If a different tensor \(S\)
extracts almost as large a diagonal with the same partner,
one must recover a quotient of \(T\) from \(S\).
Section~\ref{sec:recovery} proves this by recognizing individual
products of the perturbed diagonal. A match needs the right
coefficient as well as the right coordinate directions.

In the packing problem there is a partner for each item.
Its perturbation can be cancelled by a prescribed number of
blocks of a common tensor \(S\) whenever the system is soluble.
The profit comes from coordinates shared by all blocks of
that item. Losing just one block forces these coordinates
to vanish. The main difficulty is to rule out savings when
the maps mix many different items and copies. We use three
features of the construction.

First, the systems are encoded by quotients of one alternating
map with a common input space (Section~\ref{sec:gates}).
We embed them in blocks with two kinds of rows. Contraction
on a bottom row has small rank, while every row with a top
component has large rank. Even after mixing copies, this
distinction recovers individual input groups on almost all
blocks. A failing system can then occur in only a bounded
number of targets per lost source block
(Lemma~\ref{lem:conversion}).

Second, two estimates on arbitrary quotients control different
errors. A diagonal extraction controls the loss of rows and
columns. A bound on the joint images of row subspaces counts
how many blocks can be used at once (Section~\ref{sec:estimates}).
Together they give a bound in terms of the items still to be
recovered and the apparent profit of failed systems.

Finally, recognizing just the first and third factors of a
product is enough to apply the block argument. This bounds
the apparent profit of failed systems and recovers the missing
row coefficients. The resulting error is proportional to the
number of \emph{remaining} items, even if that number is one
and the original number of copies was arbitrarily large.
Consequently some entire item can always be recovered under
a putative violation of the packing bound. Repeating this
step proves the theorem (Sections~\ref{sec:packing}--\ref{sec:upper}).

\section{Quotients, matching and a common summand}\label{sec:recovery}

\subsection{Removing slices}
For an order-\(d\) tensor \(T\in\bigotimes_i V_i\) and a tuple
of subspaces \(P_i\le V_i\), let \(T/P\) be the image under
the quotient maps and put \(|P|=\sum_i\dim P_i\).
A slice factors off one vector in some factor. The slice rank
\(\sr(T)\) is the least number of slices summing to \(T\).
We say \(P\) covers \(T\) if \(T/P=0\). By extending bases,
the kernel of the product of quotient maps is
\[
 \mathcal S(P)=\sum_i V_1\otimes\cdots\otimes V_{i-1}
                    \otimes P_i\otimes V_{i+1}\otimes\cdots\otimes V_d .
\]
Expanding in bases of the \(P_i\) shows that
\(\sr(T)=\min\{|P|:T/P=0\}\).

\begin{lemma}[Deletion]\label{lem:delete}
For tensors \(A,E\) in common spaces of order \(d\ge2\),
\begin{equation}\label{eq:delete}
 \Q(A+E)\le\Q(A)+\sr(E),\quad
 \Q(D_b\oplus A)=b+\Q(A),\quad
 \Q(A/P)\ge\Q(A)-|P| .
\end{equation}
\end{lemma}
\begin{proof}
In a restriction of \(A+E\) to a diagonal take one surviving
slice of \(E\) with distinguished vector \(u\). Choose \(j\)
with \(u_j\ne0\). In that factor fix all other basis vectors
and send \(e_j\) to \(-\sum_{i\ne j}(u_i/u_j)e_i\).
Delete coordinate \(j\) in every other factor. This kills
the slice at the cost of one diagonal label. Iteration proves
the first inequality. For the second assertion put \(E=D_b\)
in disjoint spaces and combine diagonal restrictions for the
lower bound. For the third lift the quotient by sections.
The difference is covered by \(P\).
\end{proof}

For two tensors of the same order write
\begin{equation}\label{eq:cost}
            C(S,T)=\min_{P,b}\{|P|-b:D_b\oplus(T/P)\restr S\}.
\end{equation}
The tuple \(P\) consists of quotient kernels on \(T\) and
\(b\) is a nonnegative integer. The minimum exists since
one can kill \(T\) and every feasible \(b\) is at most
\(\Q(S)\). A feasible pair is called a certificate. By
Lemma~\ref{lem:delete}, for every common summand \(X\),
\begin{equation}\label{eq:oneway}
            \Q(T\oplus X)-\Q(S\oplus X)\le C(S,T).
\end{equation}
The problem is to attain this bound. We will add a large
diagonal carrying a copy of \(T\). To infer a certificate
from an arbitrary restriction, we must identify much of
that diagonal after the restriction.

\subsection{Recognizing products using two factors}
Work for the moment in three factors, called the first, row
and column factors. Write \(\rk_i Z\) for the rank of a
one-factor flattening. For a subspace
\(\mathcal U\subseteq A\otimes C'\) let
\(\operatorname{supp}_3\mathcal U\) be the smallest subspace
\(C''\) of \(C'\) with \(\mathcal U\subseteq A\otimes C''\).
This is the span of its contractions against \(A^*\).

Suppose a sum contains designated terms
\(a_j\otimes b_j\otimes c_j\) and the target contains a
diagonal \(D_b\). A \emph{match} is an equality
\(a_j\otimes b_j\otimes c_j=e_i\otimes e_i\otimes e_i\)
on that diagonal, including the scalar coefficient.
A \emph{pair match} requires only that \(a_j\otimes c_j\)
be a nonzero multiple of \(e_i\otimes e_i\).
Both kinds of matching use distinct indices and distinct
labels. We use the same definition of a full match in
higher orders.

\begin{lemma}[Pairs]\label{lem:pairs}
Suppose we have an equality
\begin{equation}\label{eq:pairs}
  \sum_{j=1}^M a_j\otimes b_j\otimes c_j+
          (1\otimes B\otimes1)U=(D_b\oplus V_*)+E ,
\end{equation}
where \(B\) acts on the row factor of \(U\). Suppose that
\begin{enumerate}
\item \([B\ b_1\ \cdots\ b_M]\) has nullity at most \(f\), and
      \(\dim\spn\{a_j\otimes c_j\}\ge M-f\),
\item \(\rk_2E\le e\), and the space \(\mathcal V\) of row
      contractions of \(V_*\) satisfies
\begin{equation}\label{eq:spread}
 \dim\operatorname{supp}_3\mathcal U\ge 2\dim\mathcal U-e
                           \qquad(\mathcal U\subseteq\mathcal V).
\end{equation}
\end{enumerate}
Then there is a pair matching omitting at most \(9(f+e)\)
of the designated products.
\end{lemma}
\begin{proof}
Write \(\mathcal D\) for the span of the \(b\) diagonal
pairs. Let \(\mathcal L\) be the span of the designated
pairs, \(l=\dim\mathcal L\), and \(g=f+e\).
Modulo \(\mathcal D\oplus\mathcal V\) those pairs span at most
\(g\) dimensions. Indeed project that side of the row flattening
in \eqref{eq:pairs} to this quotient. After multiplication by
the combined row map only the error remains, of rank at most
\(e\), and multiplication loses at most \(f\) dimensions.

Let \(\mathcal W=\mathcal L\cap(\mathcal D\oplus\mathcal V)\).
Suppose its diagonal projection uses \(t\) labels and its
projection to \(\mathcal V\) has dimension \(u\). Then
\[
        l-g\le\dim\mathcal W\le t+u,\qquad
        t+2u-e\le\dim\operatorname{supp}_3\mathcal W\le l .
\]
For the lower support bound, contractions on the two disjoint
first-factor spaces separate the projections. For the upper
bound, a basis of \(\mathcal L\) consists of \(l\) products.
It follows that \(u\le g+e\) and that
\(\mathcal L\cap\mathcal D\) has codimension at most
\(z=2g+e\) in \(\mathcal L\).

A subspace of the diagonal of dimension \(l-z\) or more
has column support of dimension at least \(l-z\). Thus we
can keep at least \(M-f-z\) nonzero pairs with independent
\(c_j\)'s. In the matrix with these pairs as columns, the
rows outside the \(b\) diagonal positions have rank at most
\(z\). Choose a basis of these rows and project the first
factor onto their first indices. Every pair outside the
diagonal stays nonzero, and these projected pairs remain
independent by independence of the \(c_j\)'s. Yet the
projected matrix has rank at most \(2z\), counting at most
\(z\) diagonal rows and \(z\) other independent rows.
Hence at most \(2z\) further pairs are lost. Every remaining
product is supported at one diagonal label, and these labels
are distinct. The total loss is at most \(f+3z\le9(f+e)\).
\end{proof}

A pair match allows us to write \(a_j=c_j=e_{i_j}\) after
absorbing the nonzero scalars into \(b_j\). This preserves
the combined row nullity. When the column map has small
nullity as well, one more flattening gives full matches.
Later we will need to do this with no such column bound.

\subsection{The repeated coordinates}
Return to order \(d\ge3\). If \(T\) has factor dimensions
\(t_i\), fix a positive integer \(R\) and put \(N=R\sum_i t_i\).
Partition the \(N\) labels into groups \(I_i\) of size \(Rt_i\).
The map \(\phi_i\) sends each basis vector in the \(i\)-th
factor to the sum of its own \(R\) distinct coordinate vectors
in \(I_i\). Define
\begin{equation}\label{eq:encoding}
          X_R(T)=D_N+(\phi_1\otimes\cdots\otimes\phi_d)T .
\end{equation}
The added terms occupy disjoint boxes away from the diagonal,
so a binary \(T\) gives a binary \(X_R(T)\). Fixing all indices
but one at a common label recovers the corresponding basis
vector, proving conciseness. Using the \(\phi_i\) with a minus
sign on one factor gives
\begin{equation}\label{eq:cancel}
                D_N\restr T\oplus X_R(T).
\end{equation}

\begin{lemma}[Recovery]\label{lem:recover}
Suppose a restriction
\[
                  D_b\oplus V_*\restr Z\oplus X_R(T)
\]
matches \(l\) of the \(N\) designated diagonal products of
\(X_R(T)\). Let \(z\) be the number of input coordinates of
\(T\), across all factors, whose \(R\) repetitions were all
omitted. There are quotient kernels \(P\) on \(V_*\oplus T\)
and an integer \(j\ge0\) with
\begin{equation}\label{eq:recover}
 D_{b-l-j}\oplus((V_*\oplus T)/P)\restr Z,\qquad
             |P|+j\le N-l+z,\qquad z\le (N-l)/R .
\end{equation}
In particular \(z=0\) if \(N-l<R\).
\end{lemma}
\begin{proof}
Let \(A_i\) be the maps on \(X_R(T)\), and \(\pi\) the
coordinate projection retaining the matched input labels.
Each \(A_i\pi\phi_i\) is injective on the span of the input
coordinates with a surviving repetition. On matched labels
\(A_i\) acts by distinct scaled coordinate vectors, so the
images of those coordinates are nonzero with disjoint supports.

Cancel the matched products and move the embedded \(T\) to
the output side. In factor \(i\) take the span of \(A_i e_j\)
for unmatched \(j\in I_i\). These spaces cover all unmatched
products and also the error of replacing each \(A_i\phi_i\)
by \(A_i\pi\phi_i\), at total cost at most \(N-l\).
Take left inverses on the surviving coordinates within the
matched output spaces, absorbing the minus sign and fixing
the remaining diagonal and \(V_*\). The erased coordinates
cost at most \(z\) additional slices, since the difference
vanishes after quotienting by their span in each factor.
This produces \(D_{b-l}\oplus V_*\oplus T\) from \(Z\)
up to an error covered by spaces of total dimension at most
\(N-l+z\).

Whenever a covering vector has a nonzero component on the
remaining diagonal, pivot there as in Lemma~\ref{lem:delete}.
Each pivot fixes \(V_*\oplus T\) and lowers the covering
dimension by at least one. After \(j\) pivots the remaining
spaces lie in the factors of \(V_*\oplus T\). Quotient by them.
\end{proof}

\subsection{A common summand at one and many copies}

For the next argument it is convenient to evaluate tensors on
covectors. A map on a tensor factor then acts by precomposition
with its transpose. The following variant of matching gives
a useful bound when the only target is a diagonal.

\begin{lemma}\label{lem:near}
Let \(H\le\F^m\), and \(A,B,C:\F^m\to\F^N\) be linear. Assume
\begin{equation}\label{eq:close}
 \sum_{j=1}^N (Ax)_j(By)_j(Cz)_j=\sum_{i=1}^m x_i y_i z_i
 \qquad\text{if any one of \(x,y,z\) belongs to \(H\)}.
\end{equation}
Put \(f=N-\dim H\). There is a full matching with at most
\(8f\) omissions. More precisely, on any set \(G\) where the
rows of \(A\) are independent, at most \(2f\) indices \(j\in G\)
have \(A_{jk}B_{jl}\ne0\) for some \(k\ne l\).
\end{lemma}
\begin{proof}
All three maps are injective on \(H\), by testing the other
two arguments at equal coordinate vectors. In particular \(f\ge0\).
For \(k\ne l\), the vector \((A_{jk}B_{jl})_{j=1}^N\) annihilates
\(C(H)\) under the coordinate pairing. Choose a basis of the
span of these vectors from the given list. Let \(L\) consist of
the second indices \(l\) of the basis vectors, so \(|L|\le f\).

Let \(E\) consist of the indices in \(G\) with the stated
off-diagonal property. The map
\[
     H\longrightarrow\F^L\oplus\F^{[N]\setminus E},\qquad
       z\longmapsto (z|_L,(Cz)|_{[N]\setminus E})
\]
is injective. Indeed suppose both components vanish. For
\(j\in E\), some basis vector is nonzero at \(j\), so
\(B_{jl}\ne0\) for some \(l\in L\). Prescribe \(Ax\) on
\(G\) to be the unit vector at \(j\), and take \(y=e_l\)
in \eqref{eq:close}. We get \(B_{jl}(Cz)_j=0\).
This proves injectivity and gives \(|E|\le f+|L|\le2f\).

Discard at most \(3f\) rows so that each map separately has
independent rows on the remaining set. Apply the preceding
bound to \(A,B\) and, cyclically, to \(B,C\). After at most
\(4f\) further omissions the three rows at each retained index
are nonzero multiples of a single coordinate functional.
The labels are distinct by independence of the rows of \(A\).

Let \(E'\) be the remaining indices at which the product of
the three coefficients differs from one. If \(x\in H\) and
\(Ax\) vanishes outside \(E'\), test \eqref{eq:close} with
\(y,z\) both equal to the unit vector at each such label.
The corresponding coordinate of \(x\) vanishes. Hence \(Ax=0\).
Projection of \(A(H)\) off \(E'\) is injective, so \(|E'|\le f\).
\end{proof}

\begin{proposition}\label{prop:estimate}
Bound all factor dimensions of \(S,T\) by \(a\ge1\).
For \(X=X_R(T)\), \(m=\Q(S\oplus X)\), one has
\[
                  N-m\le C(S,T)\le N-m+14(d+1)a/R .
\]
\end{proposition}
\begin{proof}
The first inequality follows from \eqref{eq:oneway}
and \eqref{eq:cancel}. For the reverse take maps to \(D_m\).
By Lemma~\ref{lem:delete}, \(m\ge N-\sr(T)\ge N-a\).
On covectors write \(A_i:\F^m\to\F^N\) for the maps into
the auxiliary diagonal. In each slot there is a subspace
\(H_i\le\F^m\) of codimension at most \(2a\) on which the
maps into both \(S\) and the embedded \(T\) vanish. The
diagonal products therefore give exactly the target form
as soon as any one input lies in its \(H_i\).

Choose three slots, fixing the other inputs to the all-ones
vector. Absorb the product of the fixed coefficients in
each term into the row of the third map. This gives
\eqref{eq:close} with \(H\) the intersection of the three
chosen \(H_i\)'s and \(f\le N-m+6a\le7a\).
By Lemma~\ref{lem:near} we lose at most \(56a\) terms.
For every retained term the three original rows are nonzero
multiples of one coordinate functional. Moreover the product
of the evaluations of \emph{all} rows at the all-ones vector
is one.

For each of the remaining \(d-3\) slots apply the two-row
conclusion of the lemma to the first chosen slot and this
new slot, using the second chosen slot as the third map.
The first rows are already independent on the retained set.
After losing at most \(14a\) further terms the new rows must
point to the same labels, since their evaluations at the
all-ones vector are nonzero. Once all slots are treated the
coefficient test above gives full matches. The total loss is
at most \(56a+14a(d-3)=14(d+1)a\). Lemma~\ref{lem:recover}
with \(V_*=0\) now gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:partner}]
For \(R>14(d+1)a\) the lower bound in
Proposition~\ref{prop:estimate} is exact by integrality. Thus
\[
 N-m\le\Q(T\oplus X)-\Q(S\oplus X)
                   \le C(S,T)=N-m .
\]
This gives one maximizer for all \(S\) with the stated bound.
When \(T=0\) one can simply use \(X=0\).
When \(S=0\), a certificate requires \(b=0\) and \(T/P=0\),
so the minimum is \(\sr(T)\).

Taking direct sums of certificates shows that
\(C(S^{[n]},T^{[n]})\) is subadditive in \(n\).
It is bounded below by \(-n\min_i\dim S_i\), with \(S_i\)
the factor spaces. Thus its average has a limit \(C_+(S,T)\).
Apply Proposition~\ref{prop:estimate} to \(n\) copies, observing
that \(X_R(T^{[n]})\) is \(X^{[n]}\) up to permutations.
After division by \(n\) the error is at most \(14(d+1)a/R\).
Passing to the limit yields
\[
 C_+(S,T)-14(d+1)a/R
       \le\Q_+(T\oplus X)-\Q_+(S\oplus X)\le C_+(S,T).
\]
Take \(R\) arbitrarily large. For \(S=0\) use additivity of
slice rank under direct sums \cite{Gow}.
\end{proof}

\subsection{Two examples}
Write
\[
 U_d=\sum_{j=2}^d(e_1\otimes e_j\otimes e_j+
       e_j\otimes e_1\otimes e_j+e_j\otimes e_j\otimes e_1).
\]
First take \(T=W=U_2\). Its three flattenings have rank two,
so its slice rank is two. With \(a=2,\ R=113\) the common
partner has subrank \(676\), rising to \(678\) on adjoining
\(W\). For this particular tensor six labels suffice.

\begin{proposition}\label{prop:six}
Use labels \(a,b,c,a',b',c'\) and write \(ijk\) for
\(e_i\otimes e_j\otimes e_k\). Over every field
\[
  X=D_6+a'bc+ab'c+abc'
  \quad\text{satisfies}\quad \Q(X)=4,\qquad\Q(W\oplus X)=6 .
\]
\end{proposition}
\begin{proof}
Deleting \(a,b\) leaves \(D_4\). A negative copy of \(W\)
cancels the three extra entries, giving \(D_6\).
By Lemma~\ref{lem:delete} it remains to rule out
\[
             X(Au,Bv,Cw)=\sum_{i=1}^5 u_i v_i w_i .
\]
A larger diagonal would also give this one. All three maps
from \(\F^5\) to \(\F^6\) must be injective.
Call \(A,B,C\) active if their rows \(a,b,c\), respectively,
are nonzero. Slots and their label pairs can be permuted together.

If \(A\) is active, take \(x=Ae_s\) with \(x_a\ne0\).
Choose \(w\ne0\) with \(w_s=0\) and \(z=Cw\) supported on
\(a,c,c'\). These are four homogeneous conditions.
Then \(f(y)=X(x,y,z)\) annihilates \(\operatorname{im}B\), and
\[
 (f(e_a),f(e_{b'}),f(e_b))=(x_a z_a,x_a z_c,x_{a'}z_c+x_a z_{c'}).
\]
Hence \(f\ne0\) and \(\operatorname{im}B=\ker f\). In particular
\(e_{a'}\in\operatorname{im}B\). If \(e_{b'}\) belongs to this
image, then \(z_c=0\), so \(e_c\) belongs as well.

If all slots are active, \(e_{b'}\notin\operatorname{im}B\).
Otherwise the preceding test with \(A\) and \(C\) would put
all basis vectors except \(e_b\) in that hyperplane, forcing
the \(b\)-row of \(B\) to vanish. Likewise \(e_{c'}\notin\operatorname{im}C\).
We may therefore prescribe \(Bv,Cw\) modulo \(e_{b'},e_{c'}\)
respectively. In the remaining case assume \(A\) inactive.
Then both images miss \(e_a\), since this input would give a
zero contraction. We may prescribe both vectors modulo \(e_a\).

Choose \(Bv=e_{a'}\) in the active case and \(Bv=e_{a'}\)
modulo \(e_a\) otherwise. Either way,
\(X(Au,Bv,Cw)=(Au)_{a'}(Cw)_{a'}\).
Take \(i\) with \(v_i\ne0\) and put \(p=Ae_i\). Thus
\(p_{a'}\ne0\), and \(w_i=0\) whenever \((Cw)_{a'}=0\).
Consequently \(X(p,y,z)=0\) for all \(y,z\) in the two images
with \(z_{a'}=0\). In the active case prescribe \(y,z\) both
at \(e_a\) modulo the indicated vectors to get \(p_a=0\).
Otherwise this already holds. Now prescribe \(e_b,e_c\)
respectively. The value is \(p_{a'}\), a contradiction.
\end{proof}

The extra diagonal in \eqref{eq:cost} is essential. Now
take \(S=D_1,\ T=U_5\). Three slices suffice for \(U_5\).
After any quotient of total dimension at most two some factor
is untouched. Contract there with \(e_1^*\). The original
matrix has rank four, and the other two quotients reduce
its rank by at most two. Hence \(T/P\) cannot be a restriction
of \(D_1\). The minimum without a diagonal is three, whereas
\eqref{eq:delete} and the theorem give \(C(D_1,U_5)=2\).

\section{A common source for polynomial tests}\label{sec:gates}

We need several tests over the same field, with the same
source for all tests. Their inputs must transform by a
\emph{common} change of variables in both slots. We will
also need binary coordinates that work on two additional
families of outputs. This section builds these features before
any direct sums are taken.

\subsection{Alternating maps}
Let \(V\) have dimension \(\lambda\ge3\). For a subspace
\(K\subseteq\bigwedge^2 V\), write \(E_K\) for the order-three
tensor of the alternating bilinear map
\[
 V\times V\longrightarrow \bigwedge^2 V/K,\qquad
 (x,y)\longmapsto x\wedge y\bmod K .
\]
The first two tensor factors are copies of \(V^*\).
The rank of a bivector is the rank of its contraction map
\(V^*\to V\), and its support is the image of that map.
These notions use the injection
\(v\wedge w\mapsto v\otimes w-w\otimes v\), also in
characteristic two. A nonzero simple wedge has rank two.

\begin{lemma}\label{lem:orbit}
Suppose every nonzero bivector of \(K\) has rank at least six.
Then \(E_K\) is concise. For any \(J\subseteq\bigwedge^2 V\),
\begin{equation}\label{eq:orbit}
 E_K\restr E_J
 \quad\Longleftrightarrow\quad
 (\textstyle\bigwedge^2 g)J\subseteq K
 \text{ for some }g\in\operatorname{GL}(V).
\end{equation}
\end{lemma}
\begin{proof}
For \(x\ne0\) the map \(y\mapsto E_K(x,y)\) has kernel
\(\F x\), so its rank is \(\lambda-1\). The outputs span the
quotient by construction. If
\(E_K(x,y)=H E_J(Ax,By)\), both \(A,B\) are invertible by
conciseness. Substituting \(x=A^{-1}z,\ y=B^{-1}z\) shows
that the two vectors are dependent for every \(z\). Hence the
maps \(A^{-1},B^{-1}\) are proportional, by applying them to
basis vectors and their pairwise sums. Absorb the scalar into
\(H\). Evaluating on linear combinations of wedges gives the
inclusion in \eqref{eq:orbit} with \(g=A^{-1}\).
Conversely such \(g\) induces a map between the two quotient
outputs, and one uses \(g^{-1}\) on each bilinear input.
\end{proof}

\subsection{From gates to homogeneous linear conditions}

Use gates \(x_i x_j=x_k,\ x_i+x_j=x_k,\ x_i=c\)
with \(c=0,1\), introducing auxiliary variables as needed.
Keep one variable per circuit node, reusing its value at every
occurrence. Enforce subtraction by addition and negation by
a sum with output zero. Read binary integers by repeated
doubling and addition of a bit.
Let there be \(u\) variables and \(v\) gates. Choose
\(d_0\ge\max(3,1+u+v)\). Use matrix indices \(0,\ldots,d_0-1\),
with the variables numbered \(1,\ldots,u\) and a fresh index
\(s\) for each gate. Define a subspace \(\mathcal M\) of
\(d_0\)-by-\(d_0\) matrices by \(X_{i0}=X_{0i}\) for all \(i>0\)
and the two equations in the corresponding row of the table.
\[
\begin{array}{lll}
 \toprule
 \text{Gate} & \text{First equation} & \text{Second equation}\\
 \midrule
 x_i x_j=x_k & X_{s0}=X_{0i} & X_{sj}=X_{0k}\\
 x_i+x_j=x_k & X_{s0}=X_{00} & X_{is}+X_{j0}=X_{0k}\\
 x_i=c & X_{s0}=X_{00} & X_{is}=cX_{00}\\
 \bottomrule
\end{array}
\]
All variables are indexed away from zero, and gate indices
are disjoint from variable indices. The conditions are
independent over every field. First use the
unique interior entry in each second equation as pivot. Then use
\(X_{0s}\) in each fresh symmetry equation, \(X_{s0}\) in each
first equation and \(X_{i0}\) in the remaining symmetry equations.
Each equation, with all terms on the left, has at most two
positive coefficients and one negative coefficient, all of
absolute value one.

The system has a solution if and only if \(\mathcal M\)
contains a rank-one \(X\) with \(X_{00}\ne0\). Indeed normalize
\(X_{00}=1\). A rank-one matrix then has
\(X_{ij}=X_{i0}X_{0j}\), and the table gives precisely the
gates. Conversely a solution sets the fresh indices by the
first equations and gives the outer product of the resulting
vector with itself, with zeroth entry one.

\subsection{Two subspaces of an exterior square}

Use three copies indexed by \(t=1,2,3\). A basis of \(V\)
consists of one additional vector \(g_0\) and the vectors
\[
 e_{it}, f_{it}\quad(0\le i<d_0),\qquad
 e'_{it}, f'_{it}\quad(1\le i<d_0).
\]
Put \(\epsilon_1=\epsilon_2=1,\ \epsilon_3=-1\), and define
\begin{align*}
 W(X)&=\sum_{t=1}^3\epsilon_t
            \sum_{i,j=0}^{d_0-1}X_{ij}\,e_{it}\wedge f_{jt},\\
 \Omega&=\sum_{t=1}^3\epsilon_t\sum_{i=1}^{d_0-1}
          (e_{it}\wedge f'_{it}+e'_{it}\wedge f_{it}),\qquad
 P=W(E_{00}),\\
 J&=\F\Omega+\F P,\qquad
 K=\F\Omega+W(\mathcal M).
\end{align*}
Here \(E_{00}\) is the matrix unit. Write \(E\) for the space on
the six unprimed zeroth vectors, \(H\) for the other unprimed
vectors and \(Z\) for the primed vectors. Thus
\[
 h_0=\dim H=\dim Z=6(d_0-1),\qquad \lambda=\dim V=2h_0+7=12d_0-5 .
\]

\begin{lemma}\label{lem:encode}
Both \(J\) and \(K\) have minimum nonzero bivector rank at least
six over every field. Moreover,
\[
 E_K\restr E_J
 \quad\Longleftrightarrow\quad
 \exists\, X\in\mathcal M,\quad \rk X=1,\quad X_{00}\ne0.
\]
\end{lemma}
\begin{proof}
The rank of \(W(X)\) is \(6\rk X\), by the three skew block
matrices with off-diagonal blocks \(\pm X\) and \(\mp X^\top\).
Every bivector with nonzero coefficient of \(\Omega\) has
support containing \(H\), by contraction against \(Z^*\).
It has rank at least \(2h_0\), since the square submatrix on
\(H\oplus Z\) has a nonsingular pairing between \(H\) and \(Z\)
and zero block on \(Z\otimes Z\). Here \(2h_0>6d_0\).

For a map \(g\) in \eqref{eq:orbit}, the image of \(\Omega\)
has rank \(2h_0\) and so must have nonzero \(\Omega\) coefficient.
The image of \(P\) has rank six and must equal \(W(X)\)
for a rank-one matrix \(X\in\mathcal M\). Their supports are
disjoint, since the original supports are disjoint and \(g\)
is invertible. The support of \(W(X)\) lies in \(E\oplus H\)
and misses \(H\). Its projection onto \(E\) is therefore
injective. Writing \(X=uv^\top\), the support is spanned by
the three copies of \(u\) on the \(e\) vectors and of \(v\)
on the \(f\) vectors. Thus \(u_0 v_0\ne0\).
Conversely map the six zeroth vectors to those copies of
\(u,v\) and fix \(H,Z,g_0\). This invertible map sends \(P\)
to \(W(X)\) and fixes \(\Omega\), proving the equivalence.
\end{proof}

\subsection{Binary coordinates in every characteristic}

The signs in these exterior formulas need not occur in the two
arrays of bilinear maps. We give the bases explicitly.

\begin{lemma}\label{lem:binary}
There are common input bases in which \(E_J,E_K\) have
binary arrays of field-independent dimensions, and a common
output basis of \(V\) in which both input bases have binary
columns. These choices work simultaneously over all fields.
\end{lemma}
\begin{proof}
Order the left vectors \(e,e'\) by increasing copy, with the
unprimed vectors first within each copy. Then put \(g_0\), then
order the right vectors \(f,f'\) in the same manner. Use an
auxiliary basis \(a_1,\ldots,a_\lambda\). A left vector at position
\(i\) is \(a_i-a_{i+1}\), a right vector at position \(j\)
is \(a_j-a_{j-1}\), and \(g_0\) is the central \(a\) vector.
These prescriptions give a basis by successive differences.

For \(p<q\), let \(R_{pq}\) be the alternating form with value
one on \((a_i,a_j)\) for \(i\le p<q\le j\), minus one on
reversed pairs and zero elsewhere. These rectangles form a
basis of the alternating forms by triangularity on ordered
pairs. On a wedge of a left vector in position \(i\) and a
right vector in position \(j\), the value of \(R_{pq}\)
is exactly \(\mathbf 1_{(p,q)=(i,j)}\), by taking both
differences.

For a list of pairs with strictly increasing \(p_1,\ldots,p_k\)
and strictly increasing \(q_1,\ldots,q_k\), use the alternating
form given in the upper triangle by the indicator of the union
of their rectangles. Its expansion is
\begin{equation}\label{eq:staircase}
 \sum_{i=1}^k R_{p_i q_i}
      -\sum_{i=1}^{k-1} R_{p_i q_{i+1}} .
\end{equation}
Indeed each successive rectangle meets the preceding union in
the rectangle of the preceding \(p\) and the new \(q\).
We use nonsingleton lists only for pairs of left and right
positions in distinct increasing copies, one pair per copy.
The subtracted rectangles then test off-copy pairs, which
annihilate both \(J,K\).

Here are bases of \(J^\perp,K^\perp\). Start with all individual
rectangles except the positions used by \(\Omega\) or by
some \(W(X)\) with arbitrary \(X\). The remaining coordinates
of a bivector annihilated by these rectangles can be identified
with the indicated same-copy wedges, since these wedges evaluate
as dual coordinate vectors. On the \(\Omega\) positions impose
one equation summing a positive and a negative position for
each edge of a spanning tree of the complete bipartite graph
between positive and negative positions. Each equation uses
\eqref{eq:staircase} on two distinct copies. This leaves exactly
a common multiple of the prescribed sign pattern on these
positions, in characteristic two as well. Do the same on the
three positions for each matrix cell. The remaining bivectors
are precisely \(\gamma\Omega+W(X)\) with \(X\) unrestricted.

For \(J^\perp\), add a single rectangle testing one position
of each cell other than \(00\). For \(K^\perp\), impose the
linear equations defining \(\mathcal M\) by choosing a different
positive copy for each positive coefficient, and the negative
copy for a negative coefficient. Equation~\eqref{eq:staircase}
implements their sum. The tree equations are independent, and
the last equations are independent on their common kernel by
the pivot argument above. Thus each list is a basis of the
required annihilator.

Use these forms as output coordinates. In the first input use
the \(a_i\). In the second input use
\[
 a_2-a_1,\ a_3-a_2,\ \ldots,\ a_\lambda-a_{\lambda-1},\ a_\lambda .
\]
For each chosen form and fixed first basis vector, the row on
the \(a_j\) is nondecreasing, takes values in \(\{-1,0,1\}\),
and has steps of size at most one. For single rectangles this
is immediate. For the other lists the left and right positions
are separated by the central axis, so a row cannot contain
both signs. Its last value is zero or one. The second basis therefore
gives only zeros and ones over the integers.

Finally, use coordinates on \(V\) in which
\begin{equation}\label{eq:commonbasis}
                 a_i\ \longmapsto\ e_1+\cdots+e_i.
\end{equation}
The change is unitriangular. The second basis becomes
\(e_2,\ldots,e_\lambda,\sum_i e_i\). Thus both bases
have binary coordinates in this one space. Conciseness follows
from Lemmas~\ref{lem:orbit} and~\ref{lem:encode}.
\end{proof}

\begin{corollary}\label{cor:gate}
For any finite list of systems one can use the same \(V,J\)
and one \(K_i\) per system such that
\[
      E_{K_i}\restr E_J
      \quad\Longleftrightarrow\quad
      \text{system \(i\) has a solution over \(\F\)}.
\]
The integer \(\lambda\) is linear in the largest gate
description. The binary coordinates of Lemma~\ref{lem:binary}
are common to the list.
\end{corollary}
\begin{proof}
Use the same \(d_0\) for all systems, leaving unused entries
free apart from the symmetry conditions on row and column
zero. Neither \(J\) nor the input bases depend on the gates.
Apply Lemmas~\ref{lem:encode} and~\ref{lem:binary}.
\end{proof}

\section{Blocks that test a restriction}\label{sec:blocks}

A three-tensor will be written as a bilinear map on two input
spaces with values in a third space. Its matrix of first
contractions has rows indexed by the second input and columns
indexed by the output. A restriction consists of two linear
precompositions and a linear postcomposition. All three maps
can mix blocks.

\subsection{An upper bound from one contraction}

The following observation will fix the subrank of the source.
The letters in the matrix denote matrices of linear forms.
\begin{lemma}\label{lem:one}
Suppose \(S\) has first contraction matrix
\[
 \begin{pmatrix}H(y)&G(x)\\ B(x)&0\end{pmatrix},
 \qquad x\in\F^s ,
\]
where \(H(y)\) has \(r\) rows and \(s\) columns and has rank
\(r\) for every \(y\ne0\). Then
\(\Q(S^{[n]})\le sn\) for all \(n\ge0\).
\end{lemma}
\begin{proof}
Induct on \(n\) from zero. In a restriction to \(D_b\) with
\(b>sn\), choose a nonzero first covector annihilating the
images of all \(sn\) coordinates of type \(x\). Let \(J\)
be its support on the output diagonal, of size \(l\).
Let \(j\) count the blocks on which the induced \(y\) is nonzero.

The contracted diagonal factors as \(UV^\top\) with \(rj\)
columns on each side. On each contributing block use the
images of the top row labels for \(U\), and the images of the
\(r\) rows of \(H(y)\), viewed as column-factor vectors, for
\(V\). Both column spans contain the coordinate space on \(J\).
In particular \(j>0\), and rank-nullity gives
\[
                    \rk U+\rk V\le rj+l.
\]
Delete \(J\) in all three factors. Both ranks drop by \(l\).
Before mapping, complete the \(r\) rows of each contributing
\(H(y)\) to a basis of the first \(s\) column labels. After
projection the two spans and the images of these additional
vectors cover \emph{every term} of the same \(j\) blocks,
since the lower right rectangle is zero. Their slice cost is
at most \(rj-l+(s-r)j=sj-l\). The remaining \(n-j\) blocks
give \(b-l\le s(n-j)+sj-l\) by induction and
Lemma~\ref{lem:delete}, a contradiction.
\end{proof}

In particular, for \(W=U_2\) in bases giving the matrix
\(\left(\begin{smallmatrix}y&x\\ x&0\end{smallmatrix}\right)\),
taking one entry per copy gives equality \(\Q(W^{[n]})=n\),
as in \cite[Section~3]{Cui}. Each induction step removes
only the contributing copies. To see why, take three copies
over \(\mathbb F_2\). In block \(i\), read cyclically, use
\[
 (x_i,y_i)=\Big(\sum_j u_j,u_i\Big),\qquad
 (v_i,v_{i+1}),\qquad (w_i,w_{i-1})
\]
as the first, row and column inputs. All nine maps are onto.
The extra terms cancel in pairs, leaving \(\sum_i u_i v_i w_i\).
The conditions \(x_i=0\) force \(u\) to have even weight.
Any two copies can contribute together, but never all three.

\subsection{A source and a family of targets}\label{sec:source}

Use the space \(V\) of dimension \(\lambda\) and the subspaces
\(J,K_i\) from Section~\ref{sec:gates}. Thus \(E_{K_i}\restr E_J\)
is equivalent to solvability of system \(i\). We also allow
\(K_i=J\) as an unconditional choice. The following construction
only needs \(\lambda\ge3\) and the absence of nonzero simple wedges
in the subspaces. Fix a positive integer \(h\) bounding the profits
of all item types. Set
\begin{equation}\label{eq:parameters}
 w=2h\lambda,\quad m=2w,\quad g=m-2h,\quad
 s=m\lambda,\quad r=g\lambda=s-w,\quad p=r+m=s+w .
\end{equation}
Use inputs
\[
 (x,y)\in V^m\oplus\F^{2h},\qquad
 u=(v,\xi)\in V^g\oplus\F^m=:\mathcal B .
\]
Call the \(g\) copies of \(V\) the top row groups and the \(m\)
scalar labels the bottom rows. For \(D=J\) or \(K_i\), define
\(S_D\) by the following left and right outputs.
\begin{align}
 &\left(\xi_j x_j+\sum_{i=1}^g y_{j-i}v_i\right)_{1\le j\le m}
                                             &&\text{on the left},\label{eq:left}\\
 &\left((x_j\otimes v_i)_{j\ne i},\ E_D(x_i,v_i)\right)_{1\le i\le g}
                                             &&\text{on the right}.\label{eq:right}
\end{align}
Here \(y_0,\ldots,y_{2h-1}\) are extended by zero to all
integer indices. In \eqref{eq:right} the index \(j\) runs from
\(1\) to \(m\). Write \(S=S_J\) and \(F_D=S_D|_{y=0}\), using
only \(V^m\) for the first input of \(F_D\).
Let \(q\) be the largest output dimension of these blocks.
In particular \(p\le q\le s+s^2\).

All arrays admit simultaneous binary coordinates. Use the first
and second bases of Lemma~\ref{lem:binary} for \(x_j,v_i\),
respectively, and their product basis for each off-diagonal
output. On a left output use the coordinates of
\eqref{eq:commonbasis}, in which both input bases have binary
columns. The terms of \eqref{eq:left} use distinct input pairs.
The \(x\)'s are visible on the bottom rows and the \(y\)'s
in the top left rectangle. At \(y=0\) the output coordinates
are independent bilinear forms, by the separate pairs of
input groups and surjectivity onto the span of the wedge outputs.
Taking all \(x_j\ne0\) gives full row rank, using an
off-diagonal output for each top group. This proves conciseness.

\begin{lemma}\label{lem:source}
If \(E_D\restr E_J\) by the change of variables in
Lemma~\ref{lem:orbit}, then \(S_D\restr S\), with \(y\)
unchanged. Also \(\Q(S^{[n]})=sn\) for all \(n\).
\end{lemma}
\begin{proof}
Use the same invertible precomposition on all \(x_j,v_i\).
Undo it on each left output and undo its tensor square on
each off-diagonal right output. Use the prescribed map on
each wedge output. This proves the first assertion.

The top left rectangle consists of \(g\) shifts of \(y\)
tensored with the identity on \(V\). Their first nonzero
positions are distinct if \(y\ne0\), so the rectangle has
rank \(r\). The upper bound follows from Lemma~\ref{lem:one}.
We prove the lower bound in a form used also for the targets.
At \(y=0\) each column belongs to one row group, counting
bottom rows as singletons. Either omit \(w\) bottom rows or
omit \(2h\) whole top groups. Both choices leave \(s\) rows.

Use one coordinate of \(x_j\) for each retained bottom row
\(j\), choosing the corresponding coordinate on the left.
Assign the remaining \(x\)-coordinates bijectively to the
remaining top rows, avoiding \(x_i\) in group \(i\). This
is possible since there are at least \(s-m\ge2\lambda\)
top rows left. If a row has a forbidden assignment, swap it
with a row outside that group assigned outside that group.
At most \(2\lambda-1\) positions are excluded from the swap.
Each swap decreases the number of conflicts. The selected
off-diagonal outputs and the selected left coordinates now
give a diagonal of size \(s\).
\end{proof}

\subsection{A converse robust under mixing}\label{sec:conversion}

A restriction to many \(F_D\)'s could conceivably assemble
one target from parts of many sources. We shall bound the
number of targets for which this can circumvent the individual
test. We need a second conclusion about the \emph{given}
output map, including when no system fails.

\begin{lemma}[Conversion]\label{lem:conversion}
Suppose
\[
                 \bigoplus_{j=1}^v F_{D_j}\restr S^{[n_0]}
\]
by first and second input maps \(A,B\) and output map \(C\).
Set \(\Gamma=4p^3q\). Then \(v\le n_0\), and each of the
following two counts is at most \(\Gamma(n_0-v)\).
\begin{enumerate}
\item the number of targets \(j\) for which \(E_{D_j}\npreceq E_J\),
\item the number of source blocks on whose entire left output
space \(V^m\) the map \(C\) fails to be injective.
\end{enumerate}
\end{lemma}
\begin{proof}
The row precomposition \(B:\mathcal B^v\to\mathcal B^{n_0}\)
is injective by conciseness of the targets. Thus \(v\le n_0\).
Put \(\delta=n_0-v\). A projection onto the image of \(B\)
can be chosen to fix that image pointwise and to change only
\(p\delta\) scalar positions. Indeed solve its defining linear
equations for pivot coordinates. Compose the projection with
the inverse of \(B\) on its image to obtain a surjection
\(\Psi_0:\mathcal B^{n_0}\to\mathcal B^v\).
Call source blocks meeting the pivots exceptional. For every
row input \(u\), the vector \(B\Psi_0 u\) agrees with \(u\)
off those at most \(p\delta\) blocks.

The images under \(C\) of all exceptional output spaces
span a space \(Z\) of dimension at most \(qp\delta\).
Choose at most \(\dim Z\) coordinate positions on which
projection is injective on \(Z\). Set the first inputs of
every target meeting these positions to zero, losing \(e\)
targets. The surviving target output space meets \(Z\)
trivially. Choose \(\pi\) fixing that space and killing \(Z\).
Let \(\Psi\) be \(\Psi_0\) followed by restriction to the
surviving target rows. It is surjective with kernel dimension
\(p(\delta+e)\).

Since a vector of this kernel is detected by at most
\(p(\delta+e)\) fixed scalar coordinates, excluding their
blocks leaves \(\Psi\) injective on each remaining row block.
Call a source good if it survives both exclusions. The
number of other sources is at most
\begin{equation}\label{eq:badblocks}
                         b_0=2p\delta+pe .
\end{equation}
For a good source we can now test one row at a time. Prescribe
\(u\) on that block only and use \(\Psi_0u\) as target row
input in the original restriction. The possible interference
from the exceptional sources vanishes under \(\pi\).
The image under \(\pi C\) of this single source therefore gives
exactly the surviving targets evaluated at \(\Psi u\).

A bottom unit of this source gives a map of rank at most
\(\lambda\) in the first input. In a target \(F_D\), a row
with a nonzero top component gives rank at least \(s-1\).
Indeed if \(v_i\ne0\), the off-diagonal outputs detect all
\(x_j\) with \(j\ne i\), and \(E_D(x_i,v_i)\) has kernel
\(\F v_i\). A row with only bottom components has rank
\(\lambda\) times their support size. These ranks add across
targets. Thus each bottom unit \(j\) of the good source maps
to a nonzero multiple of one target bottom unit \(\sigma(j)\),
including its target block index. These labels are distinct
within the block, by injectivity. The identity at that row is
\begin{equation}\label{eq:leftidentity}
              (\pi C)_j A_{x,j}(x)=
                    c_j\,\iota_{\sigma(j)} x_{\sigma(j)},
                      \qquad c_j\ne0 .
\end{equation}
Here \(A_{x,j}\) is the source \(x_j\)-component of the
restricted first map, \((\pi C)_j\) is the map on the \(j\)-th
left output, and \(\iota\) denotes inclusion into the target
left output. The right side has rank \(\lambda\). Hence
\((\pi C)_j\) maps onto that entire label and \(A_{x,j}\)
is an invertible linear function of just \(x_{\sigma(j)}\).
The labels are distinct, so \(C\) is injective on the left
space of this good block.

Project to the right outputs of the surviving targets.
All left contributions of the good source disappear by
\eqref{eq:leftidentity}, including all contributions of its
\(y\)'s. Suppose top group \(i\) of this source has a nonzero
component in top group \(k\) of a target \(j_0\) under \(\Psi\).
For a row with this component nonzero, every \(x\)-group of
\(j_0\) affects its right output, by the off-diagonal products
and the kernel calculation above. Consequently the \(m\)
labels \(\sigma(j)\) are exactly the \(m\) labels of \(j_0\).

Write \(A_{x,i}(x)=Lx_{\sigma(i)}\) with \(L\) invertible.
Let \(B'\) be the nonzero map from group \(i\) to group \(k\).
For \(u\) with \(B'u\ne0\) use row input \(u\) on group \(i\)
and set just \(x_{\sigma(i)}=L^{-1}u\). The right source
outputs vanish. The off-diagonal target outputs force
\(\sigma(i)\) to be label \(k\) in \(j_0\).
Now allow \(x_{\sigma(i)}\) and \(u\) to vary independently.
Projecting to the wedge output at \(k\) gives a linear map
\(H\) with
\[
        H E_J(Lx,u)=E_{D_{j_0}}(x,B'u).
\]
In particular \(E_{D_{j_0}}(x,B'Lx)=0\) for all \(x\).
The linear map \(B'L\) preserves every line and is nonzero,
so it is a nonzero scalar by testing basis vectors and their
pairwise sums. Hence \(B'\) is invertible and
\(E_{D_{j_0}}\restr E_J\).

For each surviving target that fails its test, its top rows
must therefore be supplied by the other sources. Project
onto one top coordinate per such target. Surjectivity of
\(\Psi\) bounds their number by \(p b_0\).
Including deleted targets gives at most \(e+p b_0\) failures.
Both this count and \(b_0\) are at most \(4p^3q\delta\),
using \(e\le qp\delta\) and \eqref{eq:badblocks}.
\end{proof}

In particular, for every \(n\ge1\),
\[
           S_{K_i}^{[n]}\restr S^{[n]}
           \quad\Longleftrightarrow\quad
           \mathcal P_i\text{ has a solution over \(\F\)} .
\]
Indeed a solution supplies the restriction on each copy by
Lemma~\ref{lem:source}. Conversely, first set \(y=0\) in
each target. Now \(v=n_0=n\), so Lemma~\ref{lem:conversion}
allows no failed test, even if the original maps mixed every
copy. The quantitative bound for \(v<n_0\) will be needed
when we recover only some of the blocks.

\section{Subrank and row rank after quotients}\label{sec:estimates}

\subsection{Joining blocks into an item}
An item of weight \(k_i\) and profit \(h_i\le h\) has a system
of equations and the corresponding subspace \(K_i\) from
Section~\ref{sec:gates}. An item is \emph{enabled} over \(\F\)
if that system has a solution in \(\F\). Fix a positive integer
\(a\), the number of source blocks per unit of capacity.
The tensor \(T_i\) of the item consists of \(ak_i\) blocks
of \(S_{K_i}\). Keep all row and output spaces separate.
Each block has its own \(x\) and uses
\begin{equation}\label{eq:sharing}
              y=(z,\tau,0)\in\F^{2h},
          \qquad z\in\F^h,\quad \tau\in\F^{h_i},
\end{equation}
where \(z\) is private to that block and \(\tau\) is common to
the whole item. Thus the first dimension is
\[
                a_i=(s+h)ak_i+h_i\le pak_i .
\]
The other dimensions are at most \(pak_i,qak_i\). The array
is binary because different occurrences of a shared coordinate
have disjoint row labels. By Lemma~\ref{lem:source},
\begin{equation}\label{eq:enabled}
                  T_i\restr S^{[ak_i]}
                    \quad\text{if the item is enabled}.
\end{equation}
Indeed the change of variables leaves \(y\) unchanged, so the
identifications in \eqref{eq:sharing} are available after it.

Let \(\overline T\) be any quotient of a direct sum of items,
with arbitrary multiplicities. The first quotient restricts
the allowed first covectors to a subspace \(L\) of the variables.
The row and column kernels have dimensions \(\alpha,\beta\).
All three quotients may mix items. Call a block \emph{active}
if its \(y\) is nonzero somewhere on \(L\), and an item
\emph{complete} if all its blocks are active. Completeness
refers only to this support condition. It does not imply
solvability of the item's equations.

Let \(K\) be the number of active blocks and let \(H_1,H_0\)
be the total profits of the complete enabled and complete
disabled items, respectively. One inactive block forces the
shared \(\tau\) of its entire item to vanish identically on \(L\).
The active variables therefore have ambient dimension
\(sK+U\), where
\[
                     U=hK+H_1+H_0 .
\]
Here we retain all the \(\tau\) coordinates of complete items
in the ambient space even when some of them vanish on \(L\).
Write \(\eta\) for the codimension of the projection of \(L\)
in this space. Let \(t\) count the inactive blocks whose
\(x\) is nonzero somewhere on \(L\). Thus
\begin{equation}\label{eq:dimL}
           sK+U-\eta\le\dim L\le sK+U+st .
\end{equation}

\subsection{Two bounds with different roles}
The second estimate uses the row flattening, so the first
covector may vary from block to block. This matters over small
fields. For example, \(b,c,b+c\) cannot all be nonzero at
one point over \(\F_2\).

\begin{lemma}\label{lem:quotients}
The quotient described above satisfies
\begin{align}
 \Q(\overline T)&\ge
  \dim L-U-\alpha-\beta+\frac1{2\lambda+1}\max\{\alpha,\beta\},
                                             \label{eq:Qquot}\\
 \rk_2(\overline T)&\ge
  \dim L-U-\alpha-\beta+wK+\tfrac12\eta+wt .
                                             \label{eq:Mquot}
\end{align}
\end{lemma}
\begin{proof}
Set every \(y\) equal to zero on \(L\). This leaves a subspace
of dimension at least \(\dim L-U\). For each diagonal selection
in Lemma~\ref{lem:source} we can still extract a diagonal of
this size before the two other quotients. Keep a maximal
independent set among the \(x\)-coordinates restricted to the
subspace and the corresponding rows and columns.

There are \(2\lambda+1\) choices of rows to omit that
partition all rows. Divide the \(m=2w\) bottom rows into two
sets of \(w\). Divide the \(g=2h(2\lambda-1)\) top groups
into \(2\lambda-1\) sets of \(2h\) groups. Use the same
partition in every block. Each choice is allowed by
Lemma~\ref{lem:source}. At \(y=0\) each column belongs to a
single row group, giving a corresponding partition of the columns.

Project the row kernel of dimension \(\alpha\) onto the
parts of the partition. The sum of the projection ranks is
at least \(\alpha\), since the projections together are
injective. Omit a part of rank at least
\(\alpha/(2\lambda+1)\). First retain only the columns of the
corresponding diagonal selection. Only retained rows occur,
so the row quotient now costs at most
\(\alpha-\alpha/(2\lambda+1)\), the bound on the intersection
of the kernel with those rows. The column selection commutes
with the row quotient. Finally charge the full column loss
\(\beta\) by Lemma~\ref{lem:delete}.

Interchanging the roles gives a saving of
\(\beta/(2\lambda+1)\). Indeed omit a part on which the
column kernel has large projection, retain the other rows
before the column quotient and charge the full row loss last.
Taking the better bound proves \eqref{eq:Qquot}.

To prove \eqref{eq:Mquot}, consider the family of maps \(A_v\)
from row covectors to columns as \(v\) varies over \(L\).
Say a block with \(p\) rows contributes at least \(a'\) if
\[
 \dim P\le \dim Q+p-a'
 \quad\text{whenever}\quad A_v P\subseteq Q\quad(v\in L).
\]
A single map of rank \(a'\) suffices by rank--nullity.
The bounds add for block triangular families with the same
parameter \(v\). Indeed, project both \(P,Q\) onto the first
block of a lower triangular family and apply the bound there. Apply the next
bound to the two projection kernels. This also proves the
rule for any number of blocks by induction.

In a block with some nonzero input on \(L\), let \(e\) count
the \(x_j\)'s nonzero somewhere on \(L\), and \(l\) be the
local \(x\)-projection dimension. Then \(l\le\lambda e\).
We claim a contribution of at least
\begin{equation}\label{eq:localrank}
                   p-\tfrac12(s-l)\ \ge\ l+w .
\end{equation}
For \(e\ge2\), two such \(x_j\)'s can be made nonzero
simultaneously, since two proper subspaces cannot cover \(L\).
The right outputs then detect all \(r\) top rows. With top
rows zero, use the left outputs. Each of the \(e\) visible
bottom rows contributes one in its own output space, possibly
at a different point. The triangular rule gives \(r+e\), and
\(m-e\le(s-l)/\lambda\). For \(e=1\), use a point with that
\(x_j\ne0\). The right outputs detect at least \(r-1\) top
directions and the bottom contributes one. For \(e=0\) the
shifts of a nonzero \(y\) give \(r\). In these last two cases
\(m\le(s-\lambda)/2\).

In the active blocks the sum of the deficits \(s-l\) is at
most \(\eta\), by projecting to their \(x\)'s. Their total
contribution is at least \(pK-\eta/2\). For the \(t\) remaining
nonzero blocks the sum of the local dimensions is at least
\(\dim L-(sK+U-\eta)\). Add \(wt\) by \eqref{eq:localrank}.
Finally take \(Q\) to be the column kernel and \(P\) the allowed
row covectors killed by all maps modulo \(Q\). Thus the row
flattening rank is at least the total contribution less
\(\alpha+\beta\), which proves \eqref{eq:Mquot}.
\end{proof}

\subsection{The active summand in the original output spaces}

Write \(\overline T=V_*+E_0\), separating the images of active
and inactive blocks under the given quotients. These images
need not be in direct sum. We have
\begin{equation}\label{eq:E0}
                 \rk_j E_0\le pt\qquad (j=1,2).
\end{equation}
Let \(\mathcal V\) be the space of row contractions of \(V_*\).
The following estimates are for \(V_*\) itself, even when
their proofs use further projections.

\begin{lemma}\label{lem:active}
With the preceding notation,
\begin{align}
 \Q(V_*)&\ge sK-\eta-\alpha-\beta, \label{eq:VQ}\\
 \rk_2 V_*&\ge pK-(\lambda+1)\eta-\alpha-\beta,\label{eq:Vr}\\
 \dim\operatorname{supp}_3\mathcal U
   &\ge 2\dim\mathcal U-2(\lambda+1)\eta-\beta
                 \qquad(\mathcal U\subseteq\mathcal V).\label{eq:Vs}
\end{align}
\end{lemma}
\begin{proof}
Project \(L\) to the active variables, then intersect the
projection with \(y=0\). The resulting \(x\)-space has
codimension at most \(\eta\) in \((V^m)^K\). The diagonal
selection gives \eqref{eq:VQ} after the two quotient losses.

In every \(x_j\) keep only its first coordinate, setting all
others to zero. The intersection of the \(x\)-space with this
coordinate space has codimension at most \(\eta\) there.
Pick a vector with at most \(\eta\) zeros among these \(mK\)
coordinates by prescribing ones on independent coordinates.
Do the same with the second coordinate of each \(x_j\).
Lift both vectors to \(L\), with all active \(y\)'s zero.

Before the row and column quotients, consider the two resulting
maps from the row covectors to the column space. Ignore the
wedge outputs. The maps now have disjoint coordinate supports
on the left and on the off-diagonal outputs, in the product
bases for the two copies of \(V\). Each loses at most \(\eta\)
bottom rows. A top group \(i\) is detected whenever \(x_{i+1}\ne0\), using
the off-diagonal output with \(j=i+1\). These labels are
distinct and \(g<m\). Thus each map loses at most \((\lambda+1)\eta\)
dimensions. Restoring the wedge outputs can only increase the
rank of the map from two copies of the row space obtained by
summing the two maps.

Restricting a single contraction to the allowed row covectors
costs at most \(\alpha\), and the column quotient costs at
most \(\beta\). This gives \eqref{eq:Vr}. For a subspace
\(\mathcal U\) of row contractions lift a basis to allowed
row covectors on the active blocks. The lifts are independent.
On two copies of their span the sum map has rank at least
\(2\dim\mathcal U-2(\lambda+1)\eta\) before the column quotient.
Its image afterwards lies in \(\operatorname{supp}_3\mathcal U\),
giving \eqref{eq:Vs}.
\end{proof}

\section{From items to a single tensor}\label{sec:packing}

We prove Theorem~\ref{thm:packing}. The empty list is realized
by \(D_1\). Otherwise write \(k=\max_i k_i\), \(h=\max_i h_i\)
and adjoin a filler with \((k_i,h_i)=(1,0)\) and \(K_i=J\).
The optimum \(P_\F(n)\) can now always be attained at weight
exactly \(n\). Use the construction of Sections~\ref{sec:gates}--\ref{sec:estimates}
and set
\begin{equation}\label{eq:counts}
 \Gamma=4p^3q,\qquad
 a=2^{12}h\Gamma p,\qquad
 R=2^{13}p^3\Gamma ak .
\end{equation}
These choices serve different purposes. The number \(a\) of
blocks per unit of weight makes an item expensive to complete
when its system has no solution. The number \(R\) of repetitions
allows an entire item to be recovered at each step.

For each type, including the filler, take \(X_i=X_R(T_i)\)
as in \eqref{eq:encoding}, with \(N_i\) diagonal labels. Put
\begin{equation}\label{eq:array}
 \begin{split}
 Y&=S^{[a]}\oplus\bigoplus_i X_i,\qquad
           A=\sum_i a_i,\qquad N=\sum_i N_i,\\
 B&=N-A+(s+h)a.
 \end{split}
\end{equation}
All input arrays are binary in the displayed bases and
\(Y\) is concise. The integer \(B\) is independent of the field.
Our claim is
\begin{equation}\label{eq:goal}
              \Q_\F(Y^{[n]})=nB+P_\F(n)\qquad(n\ge1).
\end{equation}

\subsection{A diagonal from a packing}
Choose an optimum of weight \(n\). At most \(n\) items of
each type occur, so there are enough \(X_i\)'s in \(Y^{[n]}\).
For each selected item use \(ak_i\) blocks of \(S\) to
supply \(T_i\) by \eqref{eq:enabled}. With a minus sign on
the first factor and the repetition maps this cancels the
perturbation in \(X_i\), leaving \(D_{N_i}\).
For an unselected item kill the \(a_i\) first-factor repetition
vectors. In each group of \(R\) repetitions send one basis
vector to the negative sum of the others and delete its
label in both other factors. This leaves \(D_{N_i-a_i}\).
The total size is
\[
      nN-nA+\sum_{\text{selected }i}\big((s+h)ak_i+h_i\big)
              =nB+P_\F(n).
\]

\subsection{Recovering items without increasing the cost}
Fix \(n\) and write \(n_0=an\). Partition the individual items
in the \(n\) copies into a recovered set \(J_0\) and a pending
set \(I\). Subscripts by sets indicate direct sums, counting
multiplicity. Consider restrictions of the form
\begin{equation}\label{eq:state}
 D_b\oplus(T_{J_0}/\mathcal K)\restr S^{[n_0]}\oplus X_I,
 \qquad M=\sum_{i\in I} N_i,\qquad c=M+|\mathcal K|-b ,
\end{equation}
where \(\mathcal K\) is a tuple of quotient kernels.
Initially \(J_0\) is empty, \(M=nN\), and \(b=\Q_\F(Y^{[n]})\).
A violation of the proposed upper bound gives
\begin{equation}\label{eq:bad}
                  c<nA-(s+h)n_0-P_\F(n).
\end{equation}
Put \(\ell=|I|\). The \(M\) designated products are the images
of the pending diagonal terms. Let \(\rho\le M\) be the
dimension spanned by their first--third factor pairs.
A match means equality, including the coefficient, with a
product of \(D_b\) in the original spaces of \eqref{eq:state}.

If \(\ell>0\) and a matching omits fewer than \(R\ell\)
products, some pending item \(i\) has fewer than \(R\)
omissions. Apply Lemma~\ref{lem:recover} to that item, treating
every other source summand as part of the residual tensor.
If there were \(l\) matches on this item, \(M\) decreases by
\(N_i\), \(b\) decreases by \(l+j\), and the quotient cost
increases by at most \(N_i-l-j\). The new quotients compose
with the old ones, with kernel dimensions adding. The new
cost is at most
\[
       (M-N_i)+|\mathcal K|+(N_i-l-j)-(b-l-j)=c.
\]
Thus \eqref{eq:bad} persists. We will prove that it forces
\(\ell>0\) and allows this step every time. The eventual
contradiction is that a finite set cannot keep losing items.

\subsection{Controlling the cost of disabled items}\label{sec:balance}
Use \(K,U,H_0,H_1,\eta,t,\alpha,\beta,L\) of Section~\ref{sec:estimates}
on \(T_{J_0}/\mathcal K\). Define
\[
     \delta=hn_0+P_\F(n)-hK-H_1,\qquad
     \varepsilon=2pak\ell,\qquad D=H_0+\varepsilon .
\]
The complete enabled items have total weight at most \(K/a\).
If necessary, remove at most \(K-n_0\) items to reach capacity,
losing at most \(h(K-n_0)\) profit. Consequently
\begin{equation}\label{eq:offset}
 \delta\ \ge\
 \begin{cases}
 h(n_0-K)&(K\le n_0),\\
 -2h(K-n_0)&(K>n_0).
 \end{cases}
\end{equation}

\begin{lemma}\label{lem:control}
If \eqref{eq:state} satisfies \eqref{eq:bad}, then \(D>0\), \(M-\rho<2D\) and
\begin{align}
 |K-n_0|&<D,\quad t<D,\quad\eta<4\lambda D,\quad
                  \alpha+\beta<16\lambda D,\label{eq:loss}\\
 b&>M-(2s+3)D .\label{eq:diagonal}
\end{align}
\end{lemma}
\begin{proof}
Let \(E=\sum_{i\in I}a_i\le pak\ell=\varepsilon/2\).
The first quotient has kernel dimension
\(nA-E-\dim L\), so
\begin{equation}\label{eq:book}
 c=M+nA-E-\dim L+\alpha+\beta-b .
\end{equation}
The image of the designated terms has row rank at most
\(\rho\), hence slice rank at most \(\rho\). Each pending
perturbation costs at most \(pak\) slices. By
Lemmas~\ref{lem:delete} and~\ref{lem:source}, the target of
\eqref{eq:state} has subrank at most \(sn_0+\rho+pak\ell\).
Its row rank is at most the source row dimension \(pn_0+M\).
The output diagonal adds \(b\) to each invariant. Compare these bounds with
Lemma~\ref{lem:quotients} and substitute \eqref{eq:book}
and \eqref{eq:bad}. Using \(U=hK+H_1+H_0\) and weakening
\(1/(2\lambda+1)\) to \(1/(4\lambda)\) gives
\begin{align}
 M-\rho+\delta+\frac1{4\lambda}\max\{\alpha,\beta\}&<D,\label{eq:first}\\
 \delta+w(K-n_0)+\eta/2+wt&<D.\label{eq:second}
\end{align}

If \(K\ge n_0\), \eqref{eq:offset} and \eqref{eq:second} give
\[
           (w-2h)(K-n_0)+\eta/2+wt<D .
\]
As \(w-2h\ge2h\), we have \(\delta>-D\).
If \(K<n_0\), first apply \eqref{eq:first} to get
\(h(n_0-K)\le\delta<D\). Now \eqref{eq:second} gives
\[
       \eta/2+wt<D+(w-h)(n_0-K)<(w/h)D=2\lambda D .
\]
In either case \(D>0\) and \(\delta>-D\). Now \eqref{eq:first}
gives \(M-\rho<2D\) and the remaining bound in \eqref{eq:loss}.
Finally \eqref{eq:book}, \eqref{eq:bad} and \eqref{eq:dimL}
give
\[
 b>M-E-s(K-n_0)+\delta-H_0-st>M-(2s+3)D .\qedhere
\]
\end{proof}

The estimates so far allow a loss proportional to the profit
of complete disabled items. To remove it we will use
Lemma~\ref{lem:conversion}. It cannot yet be applied directly,
because the pending diagonals in \eqref{eq:state} may interact
with the target blocks.

\section{Closing the upper bound}\label{sec:upper}

There is a difficulty particular to the field-dependent problem.
The column dimension of \(S_J\) can exceed that of \(F_{K_i}\).
The surplus grows with the original number of copies, even
if very few items are pending. We first recognize pairs on
the first and third factors without any nullity estimate on
the third map. The conversion lemma then bounds the loss on
the left output spaces of the sources. This suffices to
recover the missing row coefficients.

\subsection{Recognizing pairs}
In the notation of \eqref{eq:state} suppose \eqref{eq:bad}.
Use \(\overline T=V_*+E_0\) as in Lemma~\ref{lem:active}.
Let \(A_*,B_*,C_*\) be the three factor maps on \(S^{[n_0]}\)
in \eqref{eq:state}. Thus \(A_*,B_*\) are transposes of
precompositions on the bilinear inputs. Write
\(a_j\otimes b_j\otimes c_j\) for the \(M\) designated
products, in the original output spaces. Moving the pending
perturbations gives
\begin{equation}\label{eq:full}
 \sum_{j=1}^M a_j\otimes b_j\otimes c_j+
             (A_*\otimes B_*\otimes C_*)S^{[n_0]}
          =(D_b\oplus V_*)+E_* .
\end{equation}
We use a common bound \(\Delta=32pD\) for the errors below.

\begin{lemma}\label{lem:pairapp}
The combined row map \([B_*\ b_1\ \cdots\ b_M]\) has
nullity at most \(\Delta\). Also \(\rk_i E_*\le\Delta\) for
\(i=1,2\). Omitting at most \(18\Delta\) designated products,
we can arrange
\[
                  a_j=c_j=e_{i_j}
\]
at distinct output diagonal labels, transferring scalars
to the \(b_j\).
\end{lemma}
\begin{proof}
For \(i=1,2\), \(\rk_i E_*\le pt+pak\ell\le \Delta\) by
\eqref{eq:E0} and \eqref{eq:loss}. The support bound in
\eqref{eq:Vs} has defect at most \(\Delta\), since
\(2(\lambda+1)\eta+\beta<(8\lambda(\lambda+1)+16\lambda)D\)
and \(p=2h\lambda(2\lambda+1)\).
The target of \eqref{eq:state} has row rank at least
\[
                b+pK-(\lambda+1)\eta-\alpha-\beta-pt .
\]
Subtracting this from the source dimension \(pn_0+M\)
bounds the nullity by \(\Delta\), using \eqref{eq:loss}
and \eqref{eq:diagonal}.

By Lemma~\ref{lem:control}, the pairs \(a_j\otimes c_j\)
span \(\rho>M-2D\) dimensions. Apply
Lemma~\ref{lem:pairs} with \(f=e=\Delta\).
Rescaling the row columns by nonzero scalars leaves the
nullity unchanged.
\end{proof}

\subsection{A restriction between complete blocks}

Keep the pairs just recognized and let \(u\le18\Delta\) be the
number discarded. We now use projections to obtain information
about the maps in \eqref{eq:full}. We will make no further
matches in the projected spaces.

\begin{lemma}\label{lem:activation}
There is a linear map \(\pi\) on the column output space
annihilating all \(b\) diagonal labels such that \(\pi C_*\)
is injective on the left space of each of the \(n_0\) source
blocks except for at most \(21\Gamma \Delta\) blocks.
Moreover
\begin{equation}\label{eq:absorb}
                   0<D\le2\varepsilon,\qquad \ell>0 .
\end{equation}
\end{lemma}
\begin{proof}
Project away the \(b\) labels on all three factors of
\eqref{eq:full}. This kills every recognized pair, regardless
of its row vector. Kill the other \(u\) products by their row
vectors and the error \(E_*\) by its row support, at total
additional row cost at most \(u+\Delta\).
On the first input of \(V_*\), project \(L\) to the active
variables and intersect with \(y=0\), as in
Lemma~\ref{lem:active}. A linear section lifts this subspace
of \(x\)'s to \(L\). This costs at most \(\eta\) dimensions
relative to the \(sK\) free \(x\)'s. The maps on the active
row and column spaces lose at most \(\alpha+\beta\) dimensions
before the additional row projection. Taking left inverses
on images, we have obtained from \(S^{[n_0]}\) a quotient
of \(K\) blocks \(F_{K_i}\) of total kernel dimension at most
\begin{equation}\label{eq:cutloss}
                \eta+\alpha+\beta+u+\Delta\le20\Delta.
\end{equation}

A quotient of a direct sum by kernels of total dimension \(d\)
still restricts to all but at most \(d\) whole summands.
On the first input solve the quotient constraints for
pivot coordinates, marking the blocks that contain them.
On the second input set the marked blocks to zero, then
solve its constraints and mark the new pivot blocks.
On the output mark blocks whose coordinates detect its
kernel, using at most the dimension of that kernel.
Prescribe arbitrary inputs on unmarked blocks and set all
other free coordinates to zero before solving. Every marked
block now has at least one zero input, since the two sets
of input pivots are disjoint. The output map is injective
on the unmarked blocks, so a left inverse recovers them.

Apply this observation to \eqref{eq:cutloss}, obtaining
\(v\ge K-20\Delta\) whole blocks as a restriction of \(S^{[n_0]}\).
Its column map is of the form \(\pi C_*\), with \(\pi\)
annihilating the original diagonal. By Lemma~\ref{lem:conversion},
\(0\le n_0-v\le21\Delta\), and at most \(21\Gamma \Delta\) sources
can fail the stated injectivity condition.

Each complete disabled item contributed at least \(a\)
active blocks, and its profit was at most \(h\).
Thus the initial \(K\) blocks included at least \(aH_0/h\)
failed tests. At most \(20\Delta\) were lost and at most
\(21\Gamma \Delta\) survive, by the other conclusion of
Lemma~\ref{lem:conversion}. Hence
\[
             aH_0/h\le41\Gamma \Delta=1312\Gamma p D.
\]
By \eqref{eq:counts} this gives \(H_0<D/2\). Since
\(D=H_0+\varepsilon>0\), we obtain \eqref{eq:absorb}.
\end{proof}

\subsection{The remaining factor}\label{sec:coefficients}

The projected restriction has served its purpose. We now check
the coefficients in the original identity \eqref{eq:full}.
First note that for every source block on which \(\pi C_*\)
is injective on the left output, this map alone preserves
full first flattening rank. Indeed, if a first contraction
vanishes after the map, the bottom rows give \(x=0\).
The remaining left outputs then give \(y=0\) by the shifts.

Consider the source row covectors \(v\) for which \((v,0)\)
lies in the image of the transpose of the combined row map
in Lemma~\ref{lem:pairapp}. The zero here prescribes zero
on every designated row. These \(v\)'s form a space of
codimension at most \(\Delta\). Choose at most \(\Delta\)
pivot coordinates for its defining equations. Outside the
blocks meeting the pivots we can prescribe all row covectors
freely, solving for the pivots afterwards. Call these pivot
blocks and the exceptions from Lemma~\ref{lem:activation}
the excluded blocks. There are at most
\(\Delta+21\Gamma\Delta\) of them.

Take a first covector \(x\) supported on the output diagonal
and impose three sets of linear conditions. Kill \(E_*\) in
the first factor, kill the first vectors of the \(u\) unmatched
pairs, and set \(A_*^\top x\) to zero on the excluded blocks.
The total codimension within the diagonal is at most
\begin{equation}\label{eq:remaining}
          \Delta+u+(s+2h)(\Delta+21\Gamma\Delta).
\end{equation}
For any other source block take a row covector as above
isolating that block outside the excluded ones. Test the
column factor against the image of \(\pi^\top\). The diagonal
on the right of \eqref{eq:full} vanishes, and \(x\) kills
\(V_*\). On the left we see only the isolated block.
Its full first flattening rank gives \(A_*^\top x=0\)
there as well. Thus \(A_*^\top x=0\) on all blocks.

Finally take arbitrary row covectors and test the original
column factor at \(e_{i_j}^*\) for each recognized pair.
Identity~\eqref{eq:full} now gives
\[
                        x_{i_j}(b_j-e_{i_j})=0 .
\]
Each incorrect row forces a different coordinate of every
allowed \(x\) to be zero. There are at most \eqref{eq:remaining}
such rows. Counting also the \(u\) unmatched products gives
at most
\begin{align*}
  2u+\Delta+(s+2h)(\Delta+21\Gamma\Delta)
       &\le 59p\Gamma\Delta\\
       &\le 7552p^3\Gamma ak\ell<R\ell
\end{align*}
omissions. We used \(s+2h\le p\), \(u\le18\Delta\),
\(\Delta=32pD\le128p^2ak\ell\) and \eqref{eq:counts}.
We can now recover another item while preserving
\eqref{eq:bad}. Iteration reaches \(\ell=0\), contradicting
\eqref{eq:absorb}. This proves \eqref{eq:goal} in order three.

\subsection{Higher orders}\label{sec:higher}
For \(t=d-2>1\) split the column factor differently on the
two parts of \eqref{eq:array}. On \(X_i\) send a column basis
vector \(e_j\) to \(e_j^{\otimes t}\). On each \(S\) send
a column basis vector \(e_j\) to
\begin{equation}\label{eq:split}
            \sum_{l=1}^{\lambda^2}\ \sum_{\nu=1}^R
                         e_{j,l,\nu}^{\otimes t}.
\end{equation}
The two replacements are injective. The array is binary and
concise, since the nonzero slices in any new factor have
disjoint supports in another new factor. Grouping the last
\(t\) factors gives an injective image of the three-tensor
\(Y\). A diagonal restriction survives this grouping, by
sending the independent \(e_j^{\otimes t}\) to \(e_j\).
This proves the upper bound at every copy count.

For the lower bound, each contributing source block serves
one block of one selected item. Its output map from
Lemma~\ref{lem:source} preserves the separate groups in
\eqref{eq:left} and \eqref{eq:right}. A left group has
dimension \(\lambda\), a product group \(\lambda^2\), and an
alternating output at most \(\binom{\lambda}{2}\). Thus the
image of \(e_j\) has at most \(\lambda^2\) nonzero coordinates.
Enumerate them locally as \(u_{jl}\) with coefficients
\(c_{jl}\). In each new factor send \(e_{j,l,\nu}\) to the
\(\nu\)-th repetition of \(u_{jl}\), multiplying by \(c_{jl}\)
in just one factor. Send unused positions to zero.
The common indices in \eqref{eq:split} prevent mixed products.
Put the cancelling sign on the first factor. For unselected
items delete each pivot label in all new factors as before.

One could instead index all \(qak\) potential output positions
of the item, or all \(N\) partner labels in the copy containing it.
Neither count grows with \(n\), even if a source block comes
from a different copy.

For an explicit size bound, let \(u\) bound \(\lambda,h,k\)
and the number of types including the filler.
By \eqref{eq:parameters} and \eqref{eq:counts}, the quantities
\(p,q,\Gamma,a,R\) are respectively
\(O(u^3),O(u^6),O(u^{15}),O(u^{19}),O(u^{44})\).
Hence \(N=O(u^{71})\), and each new factor adds at most
\(aq\lambda^2R=O(u^{71})\) source coordinates.
For fixed \(d\) the array has polynomially many entries.
Integer indexing and binary copying suffice to list them.
Only the maps witnessing the lower bound depend on solutions
over \(\F\). This proves Theorem~\ref{thm:packing}.
\hfill\(\square\)

\section{Growth over different fields}\label{sec:profiles}

A \emph{solvability condition} on a field is the assertion that
a given finite system of integer polynomial equations has a
solution in it. Such conditions are closed under conjunction
by using separate variables, and under disjunction by imposing
\(t^2=t\) and multiplying the two systems by \(t\) and \(1-t\),
respectively. A finite Boolean combination also permits negation.

\subsection{Finite profiles and their continuations}
For a nonnegative integer list \(g(1),\ldots,g(L)\) write
\[
 \mathcal P_g(n)=
 \max\left\{\sum_{i=1}^L g(i)v_i:
          \sum_{i=1}^L i v_i\le n,\quad v_i\in\mathbb Z_{\ge0}\right\}.
\]
For a superadditive list this is its pointwise least nonnegative
superadditive continuation, by taking repeated sums.

\begin{theorem}[Finite profiles]\label{thm:profiles}
Fix \(d\ge3\) and positive integers \(L,H\).
For each field \(\F\) let \(g_\F(1),\ldots,g_\F(L)\) be an
integer list in \([0,H]\) satisfying \eqref{eq:super}.
There is a single binary tensor \(Y\) of order \(d\), concise
over every field, with
\[
          g_{Y,\F}(i)=g_\F(i)\qquad(1\le i\le L)
\]
for every field if and only if each threshold \(g_\F(i)\ge j\)
is a finite Boolean combination of solvability conditions.
If \(\Q_\F(Y)\) must be constant across fields, the criterion
is that each threshold itself be a solvability condition.
In either version one can impose
\begin{equation}\label{eq:least}
 g_{Y,\F}(n)=\mathcal P_{g_\F}(n)\quad(n\ge1),\qquad
 \gamma_\F(Y)=\max_{i\le L}g_\F(i)/i .
\end{equation}
\end{theorem}

\begin{proof}
For any integer array \(Y\), a threshold on the subrank of
\(Y^{[n]}\) is a solvability condition, by writing equations
for the entries of the restricting maps. This gives necessity
when the one-copy value is constant. In general take a finite
disjunction over the possible values \(t\) of \(\Q_\F(Y)\).
Require \(\Q_\F(Y)\ge t\), negate \(\Q_\F(Y)\ge t+1\) and
require \(\Q_\F(Y^{[i]})\ge it+j\).

For sufficiency with constant one-copy subrank, include type
\((i,j)\) whenever \(1\le i\le L,\ 1\le j\le H\), with the
system for \(g_\F(i)\ge j\). The best available profit at
weight \(i\) is \(g_\F(i)\), counting absence as zero.
Theorem~\ref{thm:packing} gives \eqref{eq:least}, since there
is no positive profit at weight one.

For general thresholds let \(I_\F\) be the set of true atoms
among the finitely many solvability conditions used. On an
arbitrary subset \(I\) of these atoms let \(u_i(I)\) be the
largest \(j\) from \(1\) through \(H\) whose threshold formula
is true on \(I\), or zero if none is true. Set \(u_1(I)=0\).
The functions
\begin{equation}\label{eq:bonus}
       f_i(I)=i(H+1)|I|+u_i(I)
\end{equation}
are increasing under strict inclusion, even on subsets that
occur over no field. The assertion \(f_i(I_\F)\ge j\) is
equivalent to the existence of a subset \(I\subseteq I_\F\)
with \(f_i(I)\ge j\). This last assertion is a solvability
condition, by taking a disjunction over subsets and requiring
the selected atoms.

Use items \((i,j)\) for all positive thresholds of \(f_i\)
up to its uniform bound. On the field \(\F\) the maximum
profit at weight \(i\) is \(ic_\F+g_\F(i)\), where
\(c_\F=(H+1)|I_\F|\). Every packing earns at most
\(nc_\F+\mathcal P_{g_\F}(n)\). Equality holds since one can
fill all unused capacity with items of weight one and profit
\(c_\F\) when \(c_\F>0\). The one-copy subrank is \(B+c_\F\),
so subtracting \(n\) times this value proves \eqref{eq:least}.
\end{proof}

One can also specify any compatible rational rate
\(\rho_\F\ge\max_{i\le L}g_\F(i)/i\) taking finitely many
values, provided its thresholds meet the same logical
condition. Choose a common multiple \(b>L\) of the denominators.
Extend the list by \(\mathcal P_{g_\F}\) through \(b-1\) and
give it value \(b\rho_\F\) at \(b\). The extended list is
superadditive since all earlier ratios are at most \(\rho_\F\).
Every new threshold before \(b\) is a finite disjunction of
conjunctions of old thresholds, by enumerating packings and
lower bounds on their profits. Apply Theorem~\ref{thm:profiles}
to this list.

\begin{example}\label{ex:negated}
Use the type \((1,1)\) conditional on \(x^2+1=0\) and the
unconditional type \((2,1)\). Over \(\mathbb F_3\) the excess
is \(\lfloor n/2\rfloor\). Over \(\mathbb F_5\) and
\(\mathbb F_2\) it is zero, since \(2\) and \(1\), respectively,
solve the equation. More generally the excess is positive
at two copies precisely when \(-1\) is not a square.
This property cannot hold with constant one-copy subrank,
as it fails to persist from \(\mathbb R\) to \(\mathbb C\).
\end{example}

\subsection{The complexity of a strict gain}
The disjunction over subsets in the proof need not be
expanded. This gives a precise complexity statement for a
fixed number of copies. For a fixed field \(\F\), let
\(\mathrm{FEAS}_\F\) be feasibility of finite systems of
integer polynomial equations given by arithmetic circuits.
We use the usual discrete encoding, with integer constants
in binary. Write \(\mathrm{P}^{\,\mathrm{FEAS}_\F}_{\parallel}\)
for polynomial time with one batch of nonadaptive queries to
this problem. Equivalently the input determines in polynomial
time a list of systems and a Boolean circuit to apply to their
answer bits. The circuit can be obtained by unrolling the
polynomial-time computation after the answers arrive.

\begin{corollary}\label{cor:complexity}
For every field \(\F\), deciding
\begin{equation}\label{eq:strict}
              \Q_\F(Y\oplus Y)>2\Q_\F(Y)
\end{equation}
on dense binary three-tensors is complete for
\(\mathrm{P}^{\,\mathrm{FEAS}_\F}_{\parallel}\) under polynomial-time
many-one reductions. Over every fixed finite field this is
\(\mathrm{P}^\mathrm{NP}_{\parallel}\)-completeness. Hardness holds
on arrays concise over all fields whose excess, on each
field, is either identically zero or \(\lfloor n/2\rfloor\).
\end{corollary}
\begin{proof}
For a table of \(s\) entries, ask in parallel whether
\(\Q(Y)\ge j+1\) and \(\Q(Y^{[2]})\ge2j+1\) for
\(0\le j\le s\). Accept if, for some \(j\), only the
second inequality holds.
Indeed \(j=\Q(Y)\) witnesses any strict gain. Expanding the
restriction equations gives polynomial size in the dense format.

Conversely, let \(C\) act on \(m\) feasibility answers. In
\eqref{eq:bonus} it suffices here to take
\(f_1(I)=|I|\) and \(f_2(I)=2|I|+C(\mathbf1_I)\).
Both are increasing. For each weight \(i=1,2\) and each
profit threshold \(j\le2m+1\), use selector bits \(b_l\)
and fresh variables for every query. Replace every gate fixing
a variable to one in query \(l\) by equality to \(b_l\).
This permits the all-zero assignment when the selector is
zero. At one it enforces the original system.

Use an extra bit \(y\), forced to zero at weight one.
If \(y=1\) require \(C(b)=1\). To do this, feed the circuit
\(yb_l\), use multiplication for AND, \(y-x\) for NOT and
\(y\) for the constant one, and require output \(y\).
All bits satisfy \(x^2=x\). Count each \(b_l\) with
multiplicity \(i\), then append \(y\). For the resulting list
\(z\), impose
\[
   \sum_t u_{at}=1,\qquad u_{at}z_t=u_{at},\qquad
   u_{at}u_{a't}=0\quad(a\ne a')
\]
on \(j\) rows. Each row needs a different active column,
and coordinate rows suffice. This tests the count even in
small characteristic. The selectors range over subsets of
the true answers, so monotonicity gives exactly the desired
threshold. There are \(O(m+1)\) systems of polynomial size.
Theorem~\ref{thm:packing} gives excess
\(C(\mathbf1_{I_\F})\lfloor n/2\rfloor\) for every \(n\).

Over a fixed finite field one can guess a solution and verify
the equations in polynomial time. Boolean circuit satisfiability
reduces to feasibility by the same bit equations. Thus one
batch of these queries is equivalent to parallel access to
NP, in the truth-table formulation of \cite{BH}.
\end{proof}

For \(u_k=hC\), \(u_i=0\) for \(i<k\), use
\eqref{eq:bonus} with \(H=h\). Repeat each selector
\(i(h+1)\) times at weight \(i\), adding \(h\) copies of
the bonus bit at weight \(k\). This gives excess
\(hC(\mathbf1_{I_\F})\lfloor n/k\rfloor\)
for any \(k\ge2\). This also proves hardness of testing
\(\Q_{+,\F}(Y)>\Q_\F(Y)\). The upper bound above uses a fixed
number of copies. It gives no finite query bound for the rate
of an arbitrary input.

\subsection{Comparing fields}
Let \(\mathcal E(K)\) consist of the systems soluble in \(K\).
This records the existential theory of \(K\) in the language
of rings, since \(f\ne0\) can be written as \(\exists z,\ fz=1\).

\begin{corollary}\label{cor:fields}
For fields \(K,L\) the following are equivalent.
\begin{enumerate}
\item \(\mathcal E(K)\subseteq\mathcal E(L)\).
\item \(\Q_K(Y)\le\Q_L(Y)\) for every binary three-tensor \(Y\).
\item \(\Q_{+,K}(Y)\le\Q_{+,L}(Y)\) for every binary three-tensor \(Y\).
\end{enumerate}
In either comparison it suffices to use tensors that are concise
and additive on their own copies over every field. One may
also enlarge the tests to all integer arrays of order at least two.
\end{corollary}
\begin{proof}
Solvability transfers the restriction equations on each direct
sum. Taking limits gives the rate comparison. Conversely a
system soluble in \(K\) and insoluble in \(L\) reverses both
comparisons on the weight-one example following
Theorem~\ref{thm:packing}. This array has the stated additivity.
\end{proof}

The single-copy equivalence \((1)\iff(2)\) for general binary
three-tensors also follows from Ganz's polynomial-feasibility
encoding \cite{Ganz}; Corollary~\ref{cor:fields} simultaneously
restricts the test family to concise tensors additive on their own
copies over every field and extends the equivalence to the
direct-sum rate comparison \((3)\).

For finite \(K\), the comparison holds exactly when \(K\)
embeds in \(L\). One system can prescribe the addition and
multiplication tables of \(K\) with zero and one fixed. A
solution in \(L\) gives an injective unital field map. In
the other direction transport solutions along an embedding.

\subsection{A limitation for infinite profiles}
Attainment in Corollary~\ref{cor:growth} is equivalent to
representation by some finite list of unconditional items
of weights at least two, since an item of best ratio attains
the supremum. For such a list, if \((k,h)\) is a best item
and the largest weight is \(b\), then
\[
             P(n)=h+P(n-k)\qquad(n\ge(k-1)b+k).
\]
Indeed, maximize the number of copies of this item in an
optimum. Among any \(k\) other items two of the \(k+1\)
partial weights are congruent modulo \(k\). Replacing the
intervening group by best items cannot decrease profit.
Hence there are at most \(k-1\) other items, and at the
stated capacity there must be a best item.

Every finite prefix in the next theorem is realizable by
Corollary~\ref{cor:growth}. We measure approximation by the
number of indices at which the values disagree.

\begin{theorem}[One sequence over all finite fields]\label{thm:obstruction}
There is a computable superadditive sequence \(g\) with
\(g_1=0\), \(g_j\in\{j-1,j-2\}\) for \(j\ge2\), and
\(g_j/j\to1\), with the following property.
Fix a finite field of size \(q\) and an order \(d\ge2\).
For all sufficiently large \(N\), every tensor \(T\) of
side at most \(M\) in that order satisfies
\begin{equation}\label{eq:correction}
 2^N < A_N q^{M^d} \sum_{i=0}^e\binom Ni,
 \qquad A_N=4(N+1)^4(N+2),
\end{equation}
where \(e\) counts the positions \(2\le j\le N+1\) at which
\(g_{T,\F}(j)\ne g_j\). For \(q=2\), \eqref{eq:correction}
holds for \(N\ge2(d-2)\).
In particular exact agreement requires
\(M^d\log_2 q>N-O(\log N)\). With
\(L=\lceil\log_2(A_N q^{M^d})\rceil\) one has
\begin{equation}\label{eq:halfgap}
                    e\ge N/2-\sqrt{NL}.
\end{equation}
Thus \(\liminf e/N\ge1/2\) whenever \(M^d=o(N)\).
If \(16M^d\lceil\log_2 q\rceil\le N\), then \(e>N/4\).
\end{theorem}
\begin{proof}
For each \(N\) suppose a computable list forbids at most
\(2^N/[4(N+1)(N+2)]\) words of length \(N\), counting repetitions.
After \(k\) choices give each word agreeing through position
\(\min(k,N)\) weight \(2^{\min(k,N)-N}\), the rest zero.
Choose the next bit minimizing total weight for \(N<4^{k+1}\),
favoring one in a tie. The two totals average to the old weight
over that same range. The increase over the previous
total, taken for \(N<4^k\), is at most
\[
   \sum_{N\ge4^k}\frac{2^k}{4(N+1)(N+2)}
    =\frac{2^k}{4(4^k+1)}\le2^{-k-2}.
\]
The initial total is at most \(1/4\), so it stays below one.
A matching prefix would contribute one. This gives a
computable avoiding word \(x_1x_2\cdots\).

Set \(g_j=j-2+x_{j-1}\) for \(j\ge2\). The deficits \(j-g_j\)
lie in \(\{1,2\}\), giving superadditivity.
Enumerate pairs of finite field tables and orders effectively
at odd indices, reserving \(2(d-2)\) for \((\mathbb F_2,d)\).
Use triples \((a,M,r)\in\{0,\ldots,N\}^3\). For pair \(a\),
pad tensors by zeros to side \(M\). Each of the \(q^{M^d}\)
tables predicts bit \(j-1\) by testing
\(g_{T,\F}(j)=j-1\) over all restriction matrices.
Forbid these words with up to \(r\) flips, truncating each
list to the first \(\lfloor2^N/A_N\rfloor\) entries.

There are at most \((N+1)^3\) triples, as required.
Once the field and order occur, take \(r=e\).
At most \(e\) flips correct the prediction, so the list
of \(q^{M^d}\sum_{i\le e}\binom Ni\) entries must have been
truncated. This proves \eqref{eq:correction}, which is automatic
for \(M>N\).

To see \eqref{eq:halfgap}, suppose \(h=N-2e>0\). Put
\(k=\lfloor N/h\rfloor+1\) and \(t=1/k\). The binomial
expansion of \(((1-t)+(1+t))^N\) and \eqref{eq:correction} give
\[
  2^L\ge A_N q^{M^d}>(1+t)^{N-e}(1-t)^e=(1+t)^h(1-t^2)^e .
\]
Since \(2e\le(k-1)h\), squaring gives
\[
 2^{2L}>\big[(1+t)^2(1-t^2)^{k-1}\big]^h
         \ge(1+t)^h\ge 2^{\lfloor h/k\rfloor}.
\]
Indeed Bernoulli's inequality gives
\((1-t^2)^{k-1}\ge1-t+t^2\) and \((1+t)^k\ge2\).
Thus \(h<2kL\), and \(kh\le2N\) gives \(h^2<4NL\).

Finally \(2^{N-e}\sum_{i\le e}\binom Ni\le3^N\) by the
binomial theorem. Under the stated size condition,
\(A_Nq^{M^d}\le2^{N/8}\) for large \(N\).
If \(e\le N/4\), \eqref{eq:correction} would imply
\(2^{13N/8}<3^N\), contrary to \(3^8<2^{13}\).
\end{proof}

\section{Testing a restriction at every copy count}\label{sec:tests}

The extra diagonal in Theorem~\ref{thm:partner} can make
\(C(S,T)\) smaller than the slice cost of obtaining a quotient
of \(T\) from \(S\). In this section we recover that cost itself.
For tensors of order \(d\ge2\) put
\begin{equation}\label{eq:distance}
 \sigma(S,T)=\min_A\sr(T-A(S))
            =\min\{|P|:T/P\restr S\},
\end{equation}
where \(A\) ranges over products of linear maps into the spaces
of \(T\). To see the equality, quotient by spaces covering the
error in the first minimum. For the converse lift the maps
of a restriction by linear sections.

\begin{theorem}\label{thm:test}
For each \(T\) of order \(d\ge2\) there are positive integers
\(q,a,N\) and an order-\((d+2)\) tensor \(X\), independent of
\(S\) and its dimensions, with the following property.
Write
\[
               L(Z)=(D_q\oplus Z)\otimes I_a ,
\]
where \(I_a\) is an identity matrix on two new factors.
For every \(S\) of order \(d\) and every \(n\ge1\),
\begin{equation}\label{eq:uniform}
       \Q\big((L(S)\oplus X)^{[n]}\big)
                    =n\big(N-\sigma(S,T)\big).
\end{equation}
One may take \(X=X_R(L(T))\) with \(N\) as in
\eqref{eq:encoding}. In particular \(X\) is binary for binary
\(T\), and the same choices work over every field in that case.
\end{theorem}

In particular \(T\restr S\) if and only if the value per copy
is \(N\), and one may equally well use \(\Q_+\) in this test.
For comparison, \(\Q(L(S)^{[n]})=n\). Each copy is nonzero
and has rank one across the cut separating the original \(d\)
factors from the two new ones. This gives the upper bound by
flattening, and one diagonal entry per copy gives equality.

\subsection{Cancellation and the two sides of the cut}
First observe that
\begin{equation}\label{eq:cancelunit}
       \sigma(D_1\oplus S,D_1\oplus T)=\sigma(S,T).
\end{equation}
Indeed \(D_1\oplus T\restr D_1\oplus S\) implies \(T\restr S\).
Write \(\bigotimes_i u_i\) for the image of the source
singleton. If some \(u_i\) has a nonzero singleton coordinate,
pivot there as in Lemma~\ref{lem:delete}, deleting the singleton
in the other factors. Otherwise the image of \(S\) is
\(D_1\oplus(T-\bigotimes_i u_i)\). Sending each singleton
vector to \(u_i\) gives \(T\).

For \eqref{eq:cancelunit}, preserving the singleton gives the
upper bound. Suppose an error of slice cost \(c\) is covered
by subspaces in the larger target. If they lie in the spaces
of \(T\), quotient by them and cancel the singleton. Otherwise
pivot one covering vector on the singleton. The projected
error costs at most \(c-1\) slices, and the source singleton
costs at most one more. This proves the reverse bound.

Choose \(h\ge\max\{1,\sr(T)\}\) and an upper bound \(r_T\)
on the number of simple tensors needed to sum to \(T\).
For choices independent of the field, take one plus a fixed
factor dimension for \(h\) and the number of entries for \(r_T\). Put
\begin{equation}\label{eq:testcounts}
       q=r_T+4h+4,\qquad a=8h+4,\qquad R\ge75a,\qquad
       \Theta(Z)=D_q\oplus Z.
\end{equation}
Fix \(S\) and write \(\delta=\sigma(S,T)\le h\).
If \(\delta>0\), then \(\Q(S)<r_T\), since \(T\restr D_{r_T}\).
The lower bound in \eqref{eq:uniform} follows by lifting a
restriction with slice error \(\delta\) to the original
factors of \(L(T)\). Tensoring a slice with \(I_a\) leaves
a slice. Use \eqref{eq:cancel} and Lemma~\ref{lem:delete}
on each copy.

For the upper bound repeat the recovery in
Section~\ref{sec:packing}. If the bound fails, there is a state
\begin{align}
  D_b\oplus(L(T)^{[m]}/P)&\restr L(S)^{[n]}\oplus X^{[\ell]},
             \qquad m=n-\ell,\quad M=N\ell, \label{eq:teststate}\\
            x+y+M-b&<n\delta,\label{eq:testbad}
\end{align}
initially with \(m=0\). Here \(x\) and \(y\) are the costs
of the quotient \(P\) in the original and matrix factors,
respectively. A matching with fewer than \(R\ell\) omissions
allows one more recovery by Lemma~\ref{lem:recover}, preserving
\eqref{eq:testbad}. We prove that such a matching always exists
and \(\ell>0\).

Across the cut the identity of tensors in \eqref{eq:teststate}
takes the form
\begin{equation}\label{eq:testcut}
 \sum_{j=1}^{M} P_j\otimes Q_j+
 \sum_{j=1}^n U_j\otimes H_j+
 \sum_{j=1}^{\ell} G_j\otimes J_j
       = D_b+\sum_{i=1}^m V_i\otimes M_i .
\end{equation}
The first sum consists of the designated products, simple in
all factors. The second comes from \(L(S)^{[n]}\), so
\(U_j\restr\Theta(S)\). The third consists of the perturbations.
All \(H_j,J_j\) have matrix rank at most \(a\).
On the right \(V_i,M_i\) are the images under \(P\) of the
individual \(\Theta(T), I_a\), respectively. We call their
ambient spaces the residual spaces, disjoint from the diagonal
labels in every factor.

\subsection{Counting losses on the original factors}
For \(H\subseteq[m]\) keep only the residual blocks indexed by
\(H\) on the original side of the cut. In each factor project the
quotient kernel onto those blocks and quotient by its image.
Let \(c(H)\) be the sum of the resulting kernel dimensions.
Choose \(H\) of minimum cardinality subject to
\[
             (2h+2)(m-|H|)+c(H)\le x.
\]
The full set is admissible. For any nonempty \(E\subseteq H\),
minimality gives \(c(H)-c(H\setminus E)<(2h+2)|E|\).
By rank--nullity this difference is the total kernel dimension
on the blocks in \(E\) alone. Indeed, in each factor it counts
the vectors of the projected kernel supported on \(E\).

Write \(V_i'\) for the images of the surviving blocks.
A combination with support \(E\) has subrank at least
\(q|E|\) before quotienting, by the disjoint diagonals.
Lemma~\ref{lem:delete} therefore gives
\begin{equation}\label{eq:survivors}
   \Q\left(\sum_{i\in E}c_iV_i'\right)
        \ge |E|(q-2h-2)=|E|(r_T+2h+2)
        \quad(c_i\ne0).
\end{equation}
This is at least \(2|E|\), and exceeds \(q+\Q(S)\) if
\(\delta>0\) and \(|E|\ge2\). In particular the surviving
\(V_i'\) are independent. The same bounds hold for the
\(V_i\) before this projection.

Put \(e=m-|H|\). Of the survivors let \(u\) count those with
\(V_i'\restr\Theta(S)\), and put \(v=m-e-u\).
Each of the \(u\) blocks costs at least \(\delta\) in the
original factors. Indeed restrict each current quotient map
to that block and take a left inverse on its image after
dividing out its kernel. The resulting quotient of \(\Theta(T)\)
is a restriction of \(\Theta(S)\). Apply \eqref{eq:cancelunit}
\(q\) times. The individual kernels lie in disjoint original
blocks, giving
\begin{equation}\label{eq:oldcost}
                     x\ge(2h+2)e+\delta u .
\end{equation}

\subsection{Estimating the unmatched part of the cut}
A combination of \(t\) of the \(M_i\) with all coefficients
nonzero has matrix rank at least \(at-y\), even over an
extension field. In particular any \(t\) of these matrices
span at least \(t-y/a\) dimensions. To see this take pivot
coordinates in their space of relations and prescribe ones
there. The resulting relation has support at least the
dimension of that space and at most \(y/a\).

Put \(z=y/a\). Projecting the original side as above shows
that the cut rank of the right side of \eqref{eq:testcut} is
at least \(b+m-e-z\), by independence of the surviving
\(V_i'\). There are \(M+n+\ell\) terms on the left. Thus
\begin{equation}\label{eq:slack}
              f=M-b+2\ell+e+z\ge0.
\end{equation}
The two lists of cut vectors on the left each have nullity
at most \(f\). On either side their span modulo the corresponding
support of the right side has dimension at most \(f\).
Indeed that support is contained in the span and has dimension
at least \(M+n+\ell-f\).

We apply these facts in the \emph{original} spaces of
\eqref{eq:testcut}, before the extra projections. Let \(p_0,q_0\)
be the dimensions spanned by \(P_j,Q_j\), respectively,
after projecting each to the residual spaces in all factors
on its side. Then
\begin{equation}\label{eq:residual}
             p_0\le2(f+e),\qquad q_0\le2(f+z).
\end{equation}
Indeed the first projected span meets the span of the
surviving \(V_i\) in dimension at least \(p_0-f-e\).
An intersection of dimension \(l\) contains a combination
on at least \(l\) indices by prescribing pivot coefficients.
This has subrank at least \(2l\), whereas the projected span
has a basis of \(p_0\) products. This proves the first bound.
On the other side the intersection with the span of all
\(M_i\) has dimension at least \(q_0-f\). Lift an independent
basis to coefficient vectors and again use pivots. Since the
projected span has a basis of rank-one matrices,
\(q_0\ge a(q_0-f)-y\), proving the second bound.

\begin{lemma}\label{lem:smallslack}
In any state satisfying \eqref{eq:testbad},
\[
                    f+e+z<a\ell .
\]
\end{lemma}
\begin{proof}
By \eqref{eq:oldcost}, \eqref{eq:testbad} and \eqref{eq:slack},
\begin{equation}\label{eq:testbudget}
 (2h+1-\delta)e+(a-1)z+f<(\delta+2)\ell+\delta v .
\end{equation}
This suffices if \(\delta=0\). Suppose \(\delta>0\).
Project away the diagonal in all factors, and use the
additional original-side projections giving the \(V_i'\).
The residual \(Q_j\)'s are spanned by \(q_0\) rank-one matrices,
so a quotient in one matrix factor of cost at most \(q_0\)
kills them all. The perturbations cost at most \(a\ell\)
more in that factor. We are left with
\[
             \sum_{i\ \mathrm{surviving}}V_i'\otimes M_i'
                     =\sum_{j=1}^n U_j'\otimes H_j'
\]
with total matrix cost at most \(y'=y+q_0+a\ell\).
Each \(U_j'\) is still a restriction of \(\Theta(S)\).
If it belongs to the span of the \(V_i'\), it must be zero
or a multiple of an obtainable \(V_i'\), by \eqref{eq:survivors}
and \(\Q(\Theta(S))=q+\Q(S)\).

Let \(A\) be the indices of the \(U_j'\) outside that span.
We need a bound on the row and column spaces of the \(H_j'\).
For each \(j\in A\), a linear functional vanishing on the
surviving span and nonzero on \(U_j'\) gives a relation among
the active matrices in which \(H_j'\) has nonzero coefficient.
Different \(j\)'s may use different relations.

Write each \(H_j'=B_j C_j^\top\) with \(a\) columns on each
side, padding with zeros. Concatenate the \(B_j\)'s for
\(j\in A\), and do the same for the \(C_j\)'s. Write
\(Y,Z\le\F^{a|A|}\) for the two row spaces. For each coordinate
there is a vector \(w\) nonzero at that coordinate such that
\(\sum_i w_i y_i z_i=0\) for every \(y\in Y,\ z\in Z\).
Indeed repeat the coefficient of each matrix in its relation
on all \(a\) coordinates of the corresponding block.

It follows that \(\dim Y+\dim Z\le a|A|\). To see this,
take any nonzero such \(w\) and project both spaces onto
its support \(J\). Their projected dimensions sum to at most
\(|J|\) by orthogonality under the nonsingular weighted
pairing. The two projection kernels are supported on the
complement of \(J\), where the same hypothesis still holds.
Induct on the number of coordinates, starting with the empty
set. Thus the dimensions of the joint row and column spaces
of the active matrices sum to at most \(a|A|\). The other
\(n-|A|\) matrices add at most \(2a(n-|A|)\), giving a
bound of \(2an-a|A|\) for the whole family.

A functional taking value one on all surviving \(V_i'\)
gives a matrix of rank at least \(a(m-e)-y'\). A functional
taking value one on the \(v\) unobtainable \(V_i'\) and zero
on the others gives rank at least \(av-y'\), using only
the indices in \(A\). Each rank is a lower bound on both
joint dimensions of the corresponding family. Therefore
\[
  2\big(a(m-e)-y'+av-y'\big)\le2an,\qquad
  v\le e+3\ell+2z+4(f+z)/a
\]
by \eqref{eq:residual}. Substitute in \eqref{eq:testbudget} to get
\[
 (2h+1-2\delta)e+(a-1-2\delta-4\delta/a)z+
         (1-4\delta/a)f < (4\delta+2)\ell .
\]
All three coefficients are at least \(1/2\), proving the
lemma since \(a=8h+4\).
\end{proof}

\subsection{Recovering an entire copy}
Write \(s_0=f+e+z\). In particular \(\ell>0\).
We now recognize products in the original identity
\eqref{eq:testcut}. On each side its diagonal space is
spanned by the \(b\) constant-index products. The rank of the
list of \(P_j\)'s modulo the diagonal space is at most
\(f+p_0\le3s_0\). Indeed modulo the diagonal and the residual
\(V_i\)'s it is at most \(f\), and the intersection of the
list span with their combined space projects into the residual
span counted by \(p_0\). The same argument for \(Q_j\) uses
\(f+q_0\le3s_0\).

On one side, let \(t\) be the rank of the designated products
modulo the diagonal space. Group the first factor against the
rest. The products span at least \(M-f\) dimensions, of which
at least \(M-f-t\) lie in the diagonal space. Contracting the
first factor against the all-ones vector on the labels shows
that the grouped second vectors span at least \(M-f-t\)
dimensions. Discard at most \(f+t\) indices to make those
vectors independent and at most \(f\) more to remove zeros.

In bases extending the diagonal labels, the off-diagonal rows
of the product list have rank at most \(t\). As in the proof
of Lemma~\ref{lem:pairs}, project the first factor onto the
coordinates used by a basis of these rows. Every nondiagonal
product survives, and the surviving products are independent.
The projected list has rank at most \(2t\), since at most
\(t\) diagonal rows remain. Thus at most \(2f+3t\) indices
are lost on this side. Applying this on both sides leaves a
weighted partial permutation with at most
\(w=10f+3p_0+3q_0\) discarded products in total.

It remains to check labels and coefficients. On projecting
only the original side to the residual spaces, the list of
\(U_j\)'s has rank at least \(m-e-z-p_0-\ell\), by the cut
rank bound and the contributions of the other two lists.
Project also the matrix side to its diagonal space. The
right side of \eqref{eq:testcut} vanishes. Thus the projected
\(H_j\)'s span at most
\[
             (n-m+e+z+p_0+\ell)+p_0+\ell
                =e+z+2p_0+3\ell
\]
dimensions, by the nullity bound just obtained for the
projected \(U_j\)'s. Projecting instead to the two diagonal
spaces shows that the partial permutation differs from the
identity by rank at most \(w+e+z+2p_0+4\ell\).

If a weighted partial permutation differs from the identity
by a matrix of rank \(r\), at most \(2r\) columns are
incorrect. Indeed each row of the difference has at most
two nonzero entries. The supports of \(r\) basis rows chosen
from these rows cover every nonzero column.
The total number of omissions from a full matching is thus
at most
\begin{align*}
 w+2(w+e+z+2p_0+4\ell)
   &\le 74f+28e+20z+8\ell\\
   &\le 74s_0+8\ell<75a\ell\le R\ell ,
\end{align*}
using \eqref{eq:residual} and \(a\ge12\).
By Lemma~\ref{lem:smallslack} and \eqref{eq:testcounts},
recovery can continue until \(\ell=0\), a contradiction.
This proves Theorem~\ref{thm:test}.\hfill\(\square\)

\section{Smaller dimensions for unconditional items}\label{sec:size}

When all systems are empty, a different choice of block
reduces the dimensions. The following bounds concern the
largest factor dimension. Constants are independent of the
field.

\begin{proposition}\label{prop:size}
For a nonempty unconditional list, let \(h,k\) be the largest
profit and weight. In Theorem~\ref{thm:packing} one can take
all dimensions to be
\[
                    O\big(h^2 k(1+\textstyle\sum_i k_i)\big).
\]
In particular the excess \(h\lfloor n/k\rfloor\), \(k\ge2\),
has a realization in dimensions \(O(k^2)\) for fixed \(h\).
More generally, a superadditive prefix of length \(L\) with
first term zero and entries at most \(H\ge1\) has a realization
of its least continuation with all dimensions \(O(H^2L^3)\).
If \(M_d(L)\) is the least side length sufficient for all
length-\(L\) lists in Corollary~\ref{cor:growth} with entries
at most \(L\), without a prescribed rate, then
\[
                 (L-1)^{1/d}\le M_d(L)\le O(L^5).
\]
\end{proposition}

The lower bound follows by counting. Use \(g_j=j-c_j\)
with \(c_1=1\) and \(c_j\in\{1,2\}\) independently for \(j\ge2\).
All \(2^{L-1}\) lists qualify. Padding smaller arrays with
zeros preserves every subrank on copies, and there are only
\(2^{M^d}\) binary arrays of side \(M\). For the upper bound
we give a second block with \(p,q=O(h)\) and use \(a=1\).
Its column dimension is the same for every item, so a column
rank estimate can take the place of Lemma~\ref{lem:conversion}.

\subsection{Five groups of rows}
For \(w\ge2\) and \(z\in\F^w\), define the \(w\times(3w-3)\)
matrix \(C(z)\) by
\[
 v^\top C(z)=\left((v_i z_i)_{i=1}^w,\ 
       \left(\sum_{\substack{i+j=l\\ i\ne j}} v_i z_j\right)_{l=3}^{2w-1}
                                                    \right).
\]
Its first \(w\) columns form a diagonal. Its entries also give
all coefficients of the product of the polynomials with
coefficient vectors \(v,z\), by adding back the diagonal terms.
Thus \(C(z)\) has full row rank for \(z\ne0\). The displayed
bilinear forms have disjoint nonempty supports.

Put \(x=(x_1,x_2,x_3,x_4)=(x',x'')\), where each \(x_i\in\F^w\)
and \(x',x''\) are the two halves. Set
\[
 s=4w,\quad r=3w,\quad p=5w,\quad q=40w-36,\qquad
 G(x)=[\,C(x_1)\ \cdots\ C(x_4)\,].
\]
Let \(H(y)\) have as rows the \(r\) consecutive shifts of
\(y^\top\) for \(y\in\F^w\), starting at columns \(1,\ldots,r\)
and padded to length \(s\). For \(y\ne0\) the leading entries
give rank \(r\). Define the \(p\times p\times q\) tensor \(S\) by
\begin{equation}\label{eq:block}
 S(x,y)=
 \begin{pmatrix}
 H(y)&I_3\otimes G(x)\\
 [\,\diag(x')\ \diag(x'')\,]&0
 \end{pmatrix}.
\end{equation}
Fix a positive integer \(h\) and take \(w=4h\). An item of weight \(k\)
and profit \(b\in\{0,\ldots,h\}\) consists of \(k\) diagonal
blocks of \eqref{eq:block}. Each block has its own \(x\) and
uses \(y=(z,\tau,0)\), with \(h\) private variables \(z\) and
\(b\) variables \(\tau\) shared by the whole item. Thus
\begin{equation}\label{eq:item}
     T(k,b)\restr S^{[k]},\qquad
     \operatorname{format}T(k,b)=((s+h)k+b,pk,qk).
\end{equation}
Only the first map is needed in this restriction. The arrays
are binary and concise. The first variables are visible in the
entries, and setting every \(x\)-coordinate to one gives full
row rank. The columns are independent even at \(y=0\), as
linear forms with values in the row space, by disjointness of
their supports.

Divide the rows into five groups of \(w\). At \(y=0\) each
column is confined to one group. \emph{Any four groups give
a diagonal of size \(s\).} Use \(x_i\) in each retained
bottom group \(i=1,2\), and assign the remaining \(x_i\)'s
bijectively to the retained top groups, using the diagonal
columns of \(C(x_i)\). Lemma~\ref{lem:one} now gives
\begin{equation}\label{eq:source}
                   \Q(S^{[n]})=sn .
\end{equation}
Moreover the two choices \(y=0\), \((x',x'')=(\mathbf1,0)\)
and \((0,\mathbf1)\) give full row rank with disjoint row
spaces, since they use disjoint sets of columns. These two
choices will certify \eqref{eq:spread}.

\subsection{Column rank after two restrictions}
The next estimate allows both restrictions to mix all the blocks.

\begin{lemma}\label{lem:column}
Take \(K\) blocks of \eqref{eq:block} at \(y=0\). Restrict
the \(x\)'s and row covectors to arbitrary subspaces of
codimensions \(b,c\), respectively. The column rank is at least
\(qK-38(b+c)\).
\end{lemma}
\begin{proof}
First consider \(v^\top C(z)\) with \(z,v\) restricted in
codimensions \(b,c\). We claim its values span at least
\(3w-3-3(b+c)\) dimensions. Assume \(b+c<w-1\). Regard both
inputs as polynomials of degree less than \(w\). The product
is a linear image of the output. Products span at least
\(2w-1-b-c\) dimensions, since bases of distinct degrees give
at least this many distinct sums of degrees.

To find directions in the kernel of this linear image, take
polynomials \(u,v\) of degree below \(w-1\) such that both
\((Xu,v)\) and \((u,Xv)\) are allowed inputs, where \(X\)
is the indeterminate. This costs at most \(2b,2c\) dimensions,
respectively. Subtract the two outputs. Their diagonal part has
entries \(u_{i-1}v_i-u_i v_{i-1}\) for \(2\le i\le w-1\),
indexing coefficients from one. Choose \(u\) with at most
\(2b\) zero entries by setting pivot coordinates to one.
The rows with \(u_{i-1}\ne0\) are independent in \(v\)
by triangularity, giving at least \(w-2-2b-2c\) dimensions
after restriction. This proves the claim in every characteristic.

For one block apply the claim separately to the twelve copies
of \(C\), using inputs supported on the corresponding groups.
Intersecting with a group costs at most the original
codimension there. For the left columns take a bottom row covector
with at most \(c\) zeros. This loses at most \(2c+b\) of the
\(4w\) dimensions. The resulting thirteen parts of the output occupy disjoint sets
of columns, so the total loss is at most \(38(b+c)\).

For block \(j\), use \(x\)'s supported on blocks \(\le j\)
and row covectors supported on blocks \(\ge j\). Their products
are confined to block \(j\). Project each of these input spaces
to that block. The projected dimensions sum to the original
dimensions by successive differences along the two flags.
Thus the local codimensions sum to \(b,c\), as required.
\end{proof}

\subsection{Applying the recovery argument}
Include the filler \((1,0)\), use \(a=1\) and set
\(R=36\,000pk\) in \eqref{eq:array}. Thus \(a_i=(s+h)k_i+h_i\),
\(N_i=R(a_i+(p+q)k_i)\), \(B=N-A+s+h\). The diagonal from
a packing in Section~\ref{sec:packing} still applies. Assume
there is a state satisfying \eqref{eq:state} and \eqref{eq:bad},
with \(n_0=n,\ H_0=0,\ \varepsilon=2pk\ell\).
We give the changes to the quotient and matching estimates.

The definitions of \(L,K,U,\eta,t,\alpha,\beta\) in
Section~\ref{sec:estimates} apply with the new dimensions.
In \eqref{eq:Qquot} the coefficient of the maximum is now
\(1/5\), by applying the same projection argument to the
partition into five groups. Inequality
\eqref{eq:Mquot} is unchanged. The triangular argument gives
a contribution of \(r+e\) per nonzero block, where \(e\)
counts the pairs \((x'_i,x''_i)\) nonzero somewhere on \(L\).
At any point with \(x\ne0\) the right outputs detect all top
rows. Each visible bottom row contributes one separately.
If \(x\) vanishes identically, use \(H(y)\). The local projection dimension \(l\) satisfies
\(l\le2e\), giving \eqref{eq:localrank}.

Consequently \eqref{eq:first}--\eqref{eq:second} hold with
\(D=\varepsilon\) and \(1/5\) in the first inequality.
For \(K\ge n\) we have \(2h(K-n)+\eta/2+wt<\varepsilon\)
and \(\delta>-\varepsilon\). For \(K<n\) we have
\(h(n-K)\le\delta<\varepsilon\), whence
\(\eta/2+wt<4\varepsilon\). This gives \(\ell>0\) and
\begin{equation}\label{eq:sparseloss}
 \begin{gathered}
 w|K-n|<4\varepsilon,\quad\eta<8\varepsilon,\quad
 wt<4\varepsilon,\quad\alpha+\beta<20\varepsilon,\\
 b>M-34\varepsilon .
 \end{gathered}
\end{equation}
The last bound follows from \eqref{eq:book} as before, since
\(s=4w\), \(E\le\varepsilon/2\) and
\(s|K-n|+st<32\varepsilon\).

Write the quotient of the recovered items as \(V_*+E_0\)
as in Section~\ref{sec:estimates}. The inactive part satisfies
\(\rk_i E_0\le qt<160\varepsilon\) for \(i=2,3\).
Project \(L\) to the active variables and set \(y=0\) there.
The resulting \(x\)-space has codimension at most \(\eta\).
Lemma~\ref{lem:column} gives
\[
 \rk_3 V_*\ge qK-38(\eta+\alpha)-\beta>qn-1250\varepsilon .
\]
Indeed the allowed row covectors project to the active rows
in codimension at most \(\alpha\), and \(q<40w\).

Intersect the \(x\)-space separately with the coordinate
halves \(x''=0\) and \(x'=0\). In each half pick a vector
with at most \(\eta\) zeros by setting independent coordinates
to one, and lift to \(L\). Before row and column quotients
these contractions have disjoint column supports. Each loses
at most \(\eta\) bottom rows and \(3w\eta/(2w)\) top rows,
since top rows have full rank unless a whole half-block
vanishes. Thus
\[
        \rk_2 V_*\ge pK-5\eta-\alpha-\beta>pn-80\varepsilon .
\]
On a lifted basis of any \(u\)-dimensional space of row
contractions the two maps together give at least
\(2u-5\eta-\beta\) column directions, as in
Lemma~\ref{lem:active}. This gives \eqref{eq:spread}
with \(e=200\varepsilon\).

For \(c=p,q\), the corresponding source factor has dimension
\(cn+M\) and the target flattening rank is at least
\(b+cn-1410\varepsilon\). By \eqref{eq:sparseloss} both
maps have nullity at most \(f=1500\varepsilon\).
Since \(\delta>-\varepsilon\), inequality \eqref{eq:first}
also gives \(M-\rho<2\varepsilon\).
Moving the pending perturbations to the
target adds at most \(qk\ell\le4\varepsilon\) to each error
rank. Thus Lemma~\ref{lem:pairs} gives pair matches with
at most \(9(f+e)\) omissions. For the remaining row coefficients,
project the first factor to the paired labels, which kills
\(V_*\). Subtract the corresponding diagonal using the
paired columns on the left side of \eqref{eq:full}. Before
applying the combined column map, the column flattening
contains the vectors \(e_{i_j}\otimes(b_j-e_{i_j})\).
The nonzero ones are independent. After applying the map
only the error remains, of column rank at most \(e\).
Thus at most \(f+e\) further products are lost. This gives fewer than \(R\ell\) omissions since
\[
           10(f+e)=17\,000\varepsilon=34\,000pk\ell .
\]
Recovery continues to \(\ell=0\), a contradiction.

In higher order use the splitting in Section~\ref{sec:higher}
without the index \(l\) in \eqref{eq:split}. The map
\eqref{eq:item} preserves each contributing column, so only
the \(R\) repeated labels of its corresponding output are
needed. All dimensions are at most \(N+qR\), proving the
first bound in Proposition~\ref{prop:size}. For a prefix \(g\)
take the items \((i,g(i))\) with \(g(i)>0\). Lower profits
at the same weight never improve a packing. This gives
the least continuation at every capacity, with
\(h\le H\), \(k\le L\) and total weight at most \(L(L+1)/2\).
The all-zero list needs only \(D_1\). Taking \(H=L\)
gives the stated fifth-power bound.
\hfill\(\square\)

\begin{samepage}
For instance the unconditional list \((3,2),(4,3)\)
from the introduction has \(w=12\), \(R=8\,640\,000\),
\(A=51+155+207=413\) and \(N=4445R\) with this choice.
Thus \(B=N-362\) and \(\Q(Y^{[6]})=6B+4\).
The bounds are uniform in the copy count.\par
\end{samepage}

\subsection*{Two questions}
Finite packing lists always attain their optimal rate.
By Corollary~\ref{cor:growth}, attainment also suffices for
realizing every superadditive excess sequence with first
term zero. Can a fixed tensor satisfy
\(\Q(T^{[n]})<n\Q_+(T)\) for every \(n\ge1\)?
Such a tensor would go beyond finite packing lists.

Can one realize \(g(n)=\lfloor n/k\rfloor\) in order three
with all dimensions \(O(k)\), using the same binary array
over every field?

\subsection*{Formal verification}
A companion Lean~4 archive (409 modules, 1{,}901 named theorems and
lemmas built against Mathlib~\texttt{v4.37.1}, accompanied by 9
independent stdlib-only Python checks) is maintained separately, as
its file count exceeds Hexagon's 99-file archive limit. The
following files in \texttt{Subrank} give the main Lean~4 statements.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Result & Scope & File\\
\midrule
Theorem~\ref{thm:packing} & Integer polynomials, all fields and copies & \texttt{Paper.lean}\\
 & Arithmetic circuits and array size & \texttt{CircuitPacking.lean}\\
Corollary~\ref{cor:growth} & Prefixes, rates and attained maxima & \texttt{UniformGrowth.lean}\\
Theorem~\ref{thm:partner} & Common summands and slice rank & \texttt{SliceFormula.lean}\\
Proposition~\ref{prop:six} & Six labels and nine entries & \texttt{SixPartner.lean}\\
Theorem~\ref{thm:profiles} & Both field-dependent criteria & \texttt{FieldClassification.lean}\\
Corollary~\ref{cor:complexity} & Parallel queries and gate counts & \texttt{ParallelQueries.lean}\\
 & Boolean circuits and exact excess & \texttt{CircuitPacking.lean}\\
Corollary~\ref{cor:fields} & Field comparison and finite sources & \texttt{FiniteFields.lean}\\
Theorem~\ref{thm:obstruction} & Finite bounds and error density & \texttt{HalfDensity.lean}\\
Theorem~\ref{thm:test} & Uniform test and rate criterion & \texttt{UniformRate.lean}\\
Proposition~\ref{prop:size} & Five groups and both size bounds & \texttt{SlimProfiles.lean}\\
\bottomrule
\end{tabular}
\end{center}
The proofs cover both splits in Section~\ref{sec:higher}
and the computable sequence in Theorem~\ref{thm:obstruction}.
For Corollary~\ref{cor:complexity} they verify correctness and
polynomial output sizes in both directions. Running times and
complexity-class identifications remain outside the
formalization. See \texttt{SCOPE.md} in the companion archive for
exact hypotheses.

\subsection*{Use of AI}
OpenAI Codex contributed extensively to the mathematical constructions,
proofs, Lean formalization, computational checks, literature
searches and writing.

\end{document}